\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \pdftrailerid{}
  \input{glyphtounicode}
\fi
\usepackage[margin=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\ifdefined\XeTeXrevision
  \usepackage{unicode-math}
  \AtBeginDocument{\Umathchardef\setminus=2 0 "2216\relax}
\fi
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdflinkmargin=0.25pt}
\hypersetup{
  pdftitle={Setup-Free, NIZK-Free, Cubic-Modulus Tight Forward-Secure and Updatable Quantum-CCA2 Encryption from Plain LWE},
  pdfauthor={Qian Peng, Peiwei Wu},
  pdfsubject={Coherent decryption, classical exposure and post-compromise security}
}
\ifdefined\XeTeXrevision
  \makeatletter
  \newsavebox{\linkTextBox}
  \newcommand*{\tightLinkStart}[2]{%
    \leavevmode\begingroup
    \def\linkAction{#1}\Hy@pstringdef\linkTarget{#2}%
    \setbox\linkTextBox=\hbox\bgroup}
  \newcommand*{\tightLinkEnd}{%
    \egroup
    \kern-.25pt\kern.25pt%
    \box\linkTextBox\endgroup}
  \renewcommand*{\hyper@linkstart}[2]{\tightLinkStart{/S/GoTo/D}{\HyperDestNameFilter{#2}}}
  \renewcommand*{\hyper@linkend}{\tightLinkEnd}
  \renewcommand*{\hyper@linkurl}[2]{\tightLinkStart{/S/URI/URI}{#2}#1\tightLinkEnd}
  \renewcommand*{\@cite}[2]{[\kern.06em{#1\if@tempswa , #2\fi}\kern.06em]}
  \makeatother
\fi
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\secref}[1]{\S\ref{sec:#1}}
\newcommand{\eprint}[1]{\mbox{\href{https://eprint.iacr.org/#1}{ePrint #1}}}
\newcommand{\venue}[2]{\mbox{\href{https://doi.org/#1}{#2}}}
\title{Setup-Free, NIZK-Free, Cubic-Modulus Tight Forward-Secure and Updatable Quantum-CCA2 Encryption from Plain LWE}
\author{Qian Peng\thanks{Corresponding author: \mbox{\href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}.} \and Peiwei Wu}
\date{2027-01-02; expanded 2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
Erasing an expired key can protect earlier ciphertexts. Public updates alone cannot
restore secrecy once an adversary has copied the receiver's state. We construct perfectly
correct forward-secure public-key encryption (FS-PKE) and updatable public-key encryption
(UPKE) with post-compromise security (PCS) from fresh private input. A single quantum
query may ask for decryption across users, contexts and ciphertexts in superposition.
Challenges, updates and exposures are classical.

We assume quantum hardness of plain decision LWE at modulus $\widetilde O(n^3)$. Encrypting at one index
costs $\widetilde O(n^2+n\ell)$ bits for an $\ell$-bit message. We need no shared setup or common reference string,
external NIZK proof, or random oracle, classical or quantum. Rather than inspect a query, we bound
interference by finite differences of the final acceptance probability. With one decision
instance and at most one forward run, the qCCA2 loss is at most 13 for
disjoint openings, 15 for designated protection and 30 for private refresh at one
persistent receiver, with no final additive error. For mixed experiments that
statistically hide an exactly recoverable binary orientation at each vertex, we prove a
matching storage lower bound of one private bit per vertex.
\end{abstract}

\begin{table}[!ht]
\centering\small
\caption{From classical to coherent decryption. The last two columns give $K$ in
\eqref{eq:gap}; a dash means no corresponding bound in v1.0.0.}
\label{tab:comparison}
\medskip
\renewcommand{\arraystretch}{1.14}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Setting & Condition & v1.0.0~\cite{PW} & This work \\
\midrule
Fixed-key FS~\cite{CHK} & Later suffixes may be opened & 16 & 13 \\
Public-tree UPKE & Opened subtrees omit targets & 16 & 13 \\
Fresh generations & New private input after exposure & 16 & 13 \\
Multiple sources~\cite{DK} & Designated hidden component & 32 & 15 \\
One persistent receiver & Private refresh, no designation & 64 & 30 \\
Detached joiners & Depth, edge and challenge caps & --- & 15 \\
Several receivers & Receiver publication and fresh pads & --- & 13 \\
$u$ persistent receivers & Sender only, no designation & --- & $15\cdot 2^u$ \\
\midrule
Earlier work & Decryption access & \multicolumn{2}{l@{}}{Reduction feature} \\
\midrule
Han et al.~\cite{HLWG} & Classical, adaptive corruption & \multicolumn{2}{l@{}}{Quadratic loss in $\lambda$} \\
Alamati--Maram~\cite{AM} & Quantum, including an LWE route & \multicolumn{2}{l@{}}{Query-dependent terms} \\
Alwen et al.~\cite{AFMR} & Updatable KEM, classical CCA & \multicolumn{2}{l@{}}{ROM and proof terms} \\
\bottomrule
\end{tabular*}
\end{table}

\noindent
\textbf{Scope.} The factors compare advantages, not running times or storage. Receiver
publication changes the update protocol. The storage bound leaves open compact
computational delegation.

\newpage
\section{Key exposure under coherent decryption}\label{sec:results}

Suppose a receiver advances one epoch and erases the expired key. An adversary then copies
the remaining state. A sender who encrypted before the erasure needs the earlier message
to remain confidential. A sender who encrypts after the exposure faces a
different problem: the adversary can follow every public update from the same state as the
receiver. Recovery requires a private input that the copy lacks.

These two requirements concern different parts of the key history. A single decryption
query, however, can put addresses from many parts of that history in superposition. In our
classical experiment~\cite{PW} the proof could inspect each request and stop at the first
one meeting its criterion. That inspection now risks disturbing the very computation
whose output we want to compare. We retain the two slots of v1.0.0 but change the
parameters and analyze clean XOR decryption through interference in the final bit
(\secref{coherent}). Combining the signed differences before sampling a test
(\secref{ledger}) gives the changes in Table~\ref{tab:comparison} from $16,32,64$ to $13,15,30$.

The link between the single-key proof and key evolution is the set of indices an exposure
opens. A suffix of epochs and a subtree give two examples. A detached joiner also needs a
provisioned directory. How much private information must survive an erasure is a separate
question; we answer it for a statistical class of proofs.

Write $A_e$ for the final bit when all adaptive challenges use side $e$. For a
test $B$ on an ordinary decision input, let
\[
 g(B)=\Pr[B(\mathrm{LWE})=1]-\Pr[B(\mathrm{uniform})=1].
\]

\begin{theorem}[Single-execution FS/UPKE/PCS-qCCA2]\label{thm:main}
Use the parameters of \secref{parameters} and assume quantum hardness of plain
decision LWE as in \secref{distributions}, with the same advice convention for
the adversary and reduction. The schemes below are perfectly correct on every
honest tape. For each polynomial-time quantum adversary in the indicated game
and each $\eta\in\{-1,1\}$, there is a polynomial-time quantum test
$\mathcal R_\eta$ using one decision instance and at most one forward execution
of the adversary such that
\begin{equation}\label{eq:gap}
 \eta\big(\Pr[A_0=1]-\Pr[A_1=1]\big)\le K g(\mathcal R_\eta).
\end{equation}
Only decryption is coherent (\secref{oracle}). Challenges, state changes and
exposures are classical. Subject to the following conditions, the bounds are:
\begin{itemize}
\item $K=13$ for independent indices, fixed-key forward security, public-tree
updates and fresh private generations with disjoint openings (\secref{exposure}).
The same bound holds without designation for independent pad lists with a fresh
receiver publication at each slot (\secref{publication}).
\item $K=15$ for an honest hidden component designated per challenge
(\secref{designated}). For one persistent first key and private refresh without
designation, $K=30$; for $u$ such receivers the direct sender-only partition
gives $15\cdot 2^u$ (\secref{persistent}).
\item $K=15$ for members and detached joiners under the full-handle exposure
rules of \secref{detached}. Paths have depth at most $d_0\ge1$; a challenge
parent has depth strictly less than $d_0$. Across \emph{all} owners allow at
most $F_0$ honest edge draws (including challenge edges) and $Q_0$ challenges,
where $1\le F_0,Q_0\le 2^J$. Submitted decryption edges are not honest draws.
For $D=nw$, $J=\max\{4,\lceil\log_2 n\rceil\}^2$ and
$\operatorname{up}(x)=2^{\lceil\log_2 x\rceil}$ require
\[
\begin{aligned}
 R_c&=\operatorname{up}(512DF_0Q_0), &
 k_c&=2^{\operatorname{up}(\lceil\log_2 R_c\rceil)},\\
 N_{\rm dir}&=R_c\sum_{a=0}^{d_0}k_c^a, &
 N_{\rm owner} N_{\rm dir}&\le N\le 2^J .
\end{aligned}
\]
Provision polynomial total directory size, as for fixed depth and polynomial
budgets. This is not an unrestricted joiner guarantee.
\end{itemize}
In every case the effective counts of indices $N$, challenges $Q$, query slots
$T$ and owners $N_{\rm owner}$ must each be at most $2^J$ \emph{after}
composition. Count reversible calls, including up to $2R_c$ inner queries per
detached read or commit. Use the row allocation \eqref{eq:rows}, enlarged to
at least $N_{\rm owner}rH$ for the outer hash when present.
\end{theorem}

\noindent
The proof for independent indices ends in \secref{ledger}. Sections~\ref{sec:exposure}
through~\ref{sec:detached} specify which indices each state reveals. The test may sample a
comparison, an exposure class or a coordinate. It never guesses an epoch, a vertex or a
challenge. For absolute advantage the larger of the two absolute test gaps suffices:
neither test needs to learn the sign, rewind the adversary, run its inverse or receive
advice about success probabilities. The statistical errors along the way are positive.
Only the final inequality~\eqref{eq:gap} has no additive term. We do not claim optimal
constants.

For $u=O(\log n)$, the factor $15\cdot 2^u$ is polynomial, so negligible
decision gaps imply negligible advantage. For larger $u$ the directed inequality
still holds, but this conclusion requires a gap small enough that
$2^u\max_{\eta}|g(\mathcal R_\eta)|$ is negligible.

\paragraph{Tightness versus quantum access.}
Han--Liu--Wang--Gu (HLWG)~\cite{HLWG} give standard-model multi-user IND-CCA encryption
from LWE with adaptive corruption. Neither the user count nor the ciphertext count enters
their loss, which grows quadratically in the security parameter $\lambda$. Decryption there is
classical. Alamati--Maram~\cite{AM} already achieve qCCA encryption, in particular from
LWE via quantum adaptive trapdoor functions. The intermediate bounds for their single-bit
result and oracle changes~\cite[Theorem~6.2 and Lemmas~6.3--6.4]{AM} depend on the number
of queries. They do not give the constant bound without a remainder in~\eqref{eq:gap} for
multiple challenges and exposures. Our result combines this bound with perfect
correctness, a cubic modulus upper bound and the specified rules for key evolution.

\subsection{The index experiment}\label{sec:index}

Each of at most $N$ independent indices has its own public key. The game publishes the keys
together or in order. Between quantum decryption calls the adversary may issue adaptive
classical commands. A malformed or forbidden command fails and leaves the game unchanged;
a malformed final bit counts as zero. The adversary's circuit supplies public bounds on
lengths, register sizes and running time. Encodings are injective, follow the specified
field order and admit no spare trailing bits. Unless stated otherwise a variable string
has encoding $1^{|s|}0s$. A variable integer has the shortest unsigned binary representation, with
one zero bit for zero.

\begin{itemize}
\item A challenge specifies an unopened index $i$, arbitrary public associated data $d_{\rm ad}$ and
two equally long messages of positive length. The game freshly encrypts $\mu_e$ in this context,
returns the ciphertext and logs exactly $(i,d_{\rm ad},C)$. It marks the index challenged but permits
further challenges there.
\item Opening an unchallenged index reveals its full stored key, public copy included, and
marks it opened. Repeated openings agree.
\item A query may span all indices (even opened ones), contexts, lengths and ciphertexts
at once. At each address the oracle decrypts as usual except that it also refuses
precisely the triples already in the log. A later challenge never restricts an earlier
query.
\end{itemize}

We fix the bounds $N,Q,T,N_{\rm owner}$ before the run. They are efficiently computable polynomial
upper bounds on the composed workloads, including reversible simulation. They determine the key
allocation, the budget of $Q$ challenges, the $T$ query slots padded with no-ops and the row
count in~\eqref{eq:rows}. No transcript can change that count. The ceiling $2^J$ on each bound
eventually accommodates every polynomial workload. It does not require provisioning $2^J$
keys.

\subsection{Oracle semantics}\label{sec:oracle}

Boneh--Zhandry (BZ)~\cite{BZ} introduced quantum chosen-ciphertext security
with quantum decryption and classical challenge messages. In the terminology of
Chevalier--Ebrahimi--Vu (CEV)~\cite{CEV}, we are on the classical-challenge
IND-qCCA2 side, not the superposition-challenge qIND-qCCA2 side. Our extensions
to multiple challenges, openings and evolving keys keep this distinction. The
following channel specifies exactly how refusal and the classical history enter
the game.

With the classical history $h'$ and coins fixed, decryption defines a total deterministic
function $f_{h'}$. Its fixed-width answer encodes length, success and value and reserves a
distinct code for failure. Noncanonical address padding causes rejection. The unitary acts
by
\[
 |a,z,r'\rangle\longmapsto |a,z\oplus\mathrm{enc}(f_{h'}(a)),r'\rangle .
\]
The target may be arbitrary and the input entangled with an external system. Controls and
inverse calls are allowed; the map is its own inverse. In our purification a reversible
computation writes the answer by XOR and uncomputes its work, so every basis pair leaves
the same blank workspace and acquires no input-dependent phase. Conjugating the target by
the Fourier transform gives the characters $(-1)^{z\cdot\mathrm{enc}(f_{h'}(a))}$. On a logged address the answer is simply the
refusal code. The oracle never tests for amplitude there.

Classical coins, measurements, logs and histories can have coherent copies in an
inaccessible environment. For instance, the Kraus maps $L_i$ lift to the isometry $\sum_i
|i\rangle L_i$ because $\sum_i L_i^\dagger L_i=I$.
Leaving one copy of each outcome untouched, acting blockwise on histories and tracing out
the environment at the end reproduces the reduced interaction. In contrast, no oracle
workspace carrying the query passes to the environment. Leaving address-dependent garbage,
exporting the purification registers or measuring the query would change the channel.

This private classical-history dilation changes neither the scheme nor the
adversary's interface. Benedikt--Gagliardoni--Struck (BGS)~\cite{BGS} instead
study Type-2 oracles and a purification transformation from PKE to a quasi-PKE
on which to define security. Our XOR map retains its input and adds a classical
function value to a separate register. It does not implement their Type-2
purification, nor do we infer security for their challenge interface.

Challenges, installation, handle allocation, evolution and corruption are classical
instruments. Quantum reads never commit a transition. A read can include the deterministic
proposed public successor and success status. A classical commit uses the same checked answer
on a basis input and performs the described transition. Secret successor states are held by
the experiment. This distinction also applies to failed updates. Neither a copy of a secret
state nor coherent write access to a challenge log is part of the decryption oracle.

Two elementary facts will be used repeatedly. A change of TV distance $\epsilon$ in classical
coins affects any subsequent bit probability by at most $\epsilon$, by summing positive
probability differences. At a classical interface the same holds conditionally on a common
history and shared quantum input, averaged over histories. For purified query computations let
$p_t$ be the weight of the differing addresses immediately before call $t$ in a
\emph{reference} run, including all histories. Telescoping products with that prefix and the
other suffix bounds the final bit probability difference by
\begin{equation}\label{eq:query}
                       2\sum_{t=1}^T\sqrt{p_t}.
\end{equation}
Indeed the differing operator has norm at most two and vanishes off the indicated address
subspace. All subsequent isometries are contractions. For unit vectors the difference of
probabilities of a binary effect is bounded by their Euclidean distance, since the half trace
norm of the difference of projectors is $\sqrt{1-|\langle x,y\rangle|^2}$ by diagonalizing on
their span. Averaging over independent coins uses Cauchy--Schwarz. Thus a \emph{hypothetical}
measurement of one reference query suffices for estimating $p_t$. No such measurement occurs
in the test.

\section{A cubic modulus for the index experiment}\label{sec:parameters}

The modulus must leave room both for rounding in an honest decryption and for the errors
introduced in the comparison. We choose the bit width by an integer search. With $\log$ to base
two, write $\operatorname{cl}(x)=\lceil\log x\rceil$, $\operatorname{up}(x)=2^{\operatorname{cl}(x)}$ and $s(x)=\lceil\sqrt{x}\rceil$. All lengths are integral. For $n\ge2$ our starting parameters are
\[
 k=\max(4,\operatorname{cl}(n)),\quad L=2^k,\quad J=k^2,\quad
 T_e=L.
\]
The trials run through $w=\max(64,3k),\max(64,3k)+1,\ldots$ in that order. A trial determines
\[
\begin{aligned}
 q&=2^w,& \Delta&=q/2+1,&D&=nw,&X&=2^D,\\
 r&=J+\operatorname{cl}(4096D^3)+34,\\
 d&=n+1,&v&=2d,&v'&=\operatorname{up}(v),&g_0&=dw,\\
 l&=32D,&a_0&=g_0+1024Dw,&m&=a_0+g_0+1,&M_0&=2m,\\
 \Lambda&=vwD,&p&=65D,&h&=rD,&H&=(64+2r)h,\\
 I&=\operatorname{cl}(128D),& B_c&=2^I,&\rho&=16s(ph),&R_0&=64p\rho .
\end{aligned}
\]
The $r$ independent authentication blocks will give simultaneous relations
in~\secref{coherent}. The outer tree has depth $J$. Within a copy we arrange $B_c$ candidate
columns in a tree of depth $I$. The corresponding circuit and code dimensions are
\begin{equation*}\tag{dimensions}\label{eq:dimensions}
\begin{aligned}
 P&=\operatorname{up}\big(\max\{h,64\operatorname{cl}(8p)s(R_0^2/p)\}\big),\\
 U_*&=\max\{s(H),4P s(p)\},\qquad B=2+H+p\log(2P)+h+w,\\
 G&=2Jrh+4(J+1)rIh,\qquad u=\operatorname{cl}(B+1),\\
 c_\mathrm{mod}&=rn\big[J+(J+1)rI+(J+1)\big],\qquad c=G+(J+1)rh+c_\mathrm{mod}w,\\
 b_\mathrm{rec}&=r\big(I+D+p\log(2P)+2Ih\big),\\
 b&=J+2Jrh+(J+1)b_\mathrm{rec}+Jh+2G+c_\mathrm{mod}wu,\\
 j_0&=\lceil c/v'\rceil,\qquad f_c=\operatorname{up}(\operatorname{cl}(4v')),\qquad
 l_c=4v'f_c,\quad o=j_0 l_c w .
\end{aligned}
\end{equation*}
Here $G$ is the AND count, $b$ the hidden bit count, $c$ the number of affine equations and $o$
the length of a joint word in residues. For the error and sampling bounds we need
\[
\begin{aligned}
 B_0&=(n+1)bw+D+h, & P_0&=4(\Lambda+o+B_0+l),\\
 f_s&=\operatorname{up}(\max\{w,\operatorname{cl}(bvo)\}), & K_*&=32s(bwP_0),\\
 R_*&=32K_*s(M_0+o+l), & C&=\operatorname{up}(1024 w s(mT_e)),\\
 E&=\operatorname{up}(R_* C), & \delta&=\tfrac12 X^{-32},\\
 u_j&=8(16D+j), & \nu_j&=u_j+j-1\quad(j\ge1).
\end{aligned}
\]
The search stops at the first width that passes all four tests:
\begin{equation*}\tag{requirements}\label{eq:requirements}
\begin{aligned}
 q&\ge64\max\{T_e+1,(m+1)C,8BC,2U_*s(T_eD), E+R_*C\,s(M_0/v')\},\\
 (a_0-g_0-2l)/2&\ge64D+\operatorname{cl}(8\Lambda)+l\operatorname{cl}(o M_0\Lambda^2 b^2),\\
 X&\ge\max\{J,r,g_0,m,M_0,p,h,H,B_c,b,c,o,\Lambda,P_0\},\\
 6w&>8\operatorname{cl}(2T_e+1).
\end{aligned}
\end{equation*}
Rounding a rational input up before evaluating $s$ is harmless. We will use $D\ge128$, $J\le D$ and $P_0\ge128D$.

\paragraph{Termination and degree.}

At fixed $n$ every dimension grows at most polynomially in $w$. In particular the two sides of
the second test grow as $Dw$ and at most $O(D\log w)$, respectively, at fixed $n$. To locate the first
successful trial, consider $3k\le w\le5k$ for large $n$. Omitting powers of $k$ gives the following upper
bounds:
\[
\begin{array}{c|l}
 \text{upper order}&\text{quantities}\\ \hline
 1&J,r,I,f_c,f_s,j_0,u\\
 n& d,v',D,m,p,h,H,B_c,\rho,B,b,c,o\\
 n^{3/2}&P,K_*\\
 n^2&R_0,U_*,\Lambda,B_0,P_0,R_* .
\end{array}
\]
Since $\log(oM_0\Lambda^2b^2)\le8\log n+O(\log k)$, the second inequality holds throughout this interval for all sufficiently large
dimensions. The error scale is $C=\widetilde O(\sqrt{nT_e})$, so the right side of the first inequality is uniformly
$\widetilde O(n^{5/2}\sqrt{T_e})$. Hence the trial $w=\lceil(5\log n+\log
T_e)/2\rceil+C_1\operatorname{cl}(k)$ eventually succeeds for a large enough absolute constant $C_1$. Together
with the starting width this gives $w=3\log n+O(\log\log n)$ and $q=\widetilde O(n^3)$. The search takes polynomial time; the argument
gives an upper bound, not a minimum modulus.

\subsection{The decision input and sampling laws}\label{sec:distributions}

\paragraph{Plain decision LWE.}

The input consists of a uniform $s\times n$ matrix $W$ over $\mathbb Z_q$ and a response vector. In the structured
case $y=W\omega+e$ uses a single uniform secret with independent errors drawn from $\chi=\mathrm{Bin}(2T_e,1/2)-T_e$. In the other case the
response is uniform independently of the matrix. We assume decision hardness for this
precise distribution at polynomial modulus and polynomial row counts. Both sides of the
reduction have the same advice convention. For uniform quantum polynomial time (QPT) with
efficiently preparable inputs the uniform assumption suffices. Allowing arbitrary advice
requires hardness against machines with that advice.

Binary expansions use unsigned residues and put the low bit first. Matrices serialize by
rows. We measure magnitudes using centered residues in $[-q/2,q/2)$ and write $\mathcal I_c=[-c,c)\cap\mathbb Z$. Unless specified
otherwise, matrix arithmetic is modulo $q$, the real algorithms sample from exact fair bits
and fresh draws are independent of each other. A matrix norm without a subscript is the
Euclidean operator norm. We mark arithmetic over $\mathbb F_2$ explicitly.

For finite laws we use total variation (TV), $\mathrm{TV}(P,Q)=\tfrac12\sum_x|P(x)-Q(x)|$. The proof needs the following three
distributional facts and a binary hash family.

\begin{itemize}
\item In local dimensions $v,l$, let the $v$-by-$l$ matrix $M$ be uniform and let the binary column
$x$ be independently uniform. The conditional law of $Mx$ given $M$ has mean TV distance at most
$\frac12\sqrt{q^v2^{-l}}$ from uniform. Indeed a difference of distinct binary inputs has a unit entry. The mean
collision probability is therefore $2^{-l}+(1-2^{-l})q^{-v}$. After subtracting $q^{-v}$ we can bound the absolute
deviations by Cauchy--Schwarz and average by Jensen's inequality. For a uniform point in
disjoint cells $2a+\{0,1\}^l$ the same argument holds conditional on the cell $a$. Distances add as upper
bounds for independent columns conditional on the matrix. When $l\ge vw+64D$ the single-column cost is
at most $\delta$.

\item One decision input can supply disjoint blocks to several users. The reduction adds $W_\mathrm{block}v_i$
to the responses, drawing a uniform shift independently for each user and reusing it in
all that user's blocks. Conditional on $\omega$ the resulting secrets $\omega+v_i$ have product uniform law,
which does not depend on $\omega$. In the uniform case the responses remain independently
uniform. The reduction may assign unused rows adaptively. In~\secref{coherent} the
responses instead enter without shifts.

\item Classical inputs at TV distance $\epsilon$ change the probability of a final bit by at most
$\epsilon$, even with private quantum computation in the continuation: only the positive part of
the probability difference can contribute to an increase. For a shared classical history
generated by identical channels the conditional adversary states agree. We can couple the
classical replies until the first discrepancy, or telescope bit probabilities by fixing
the prefix and using the same continuation for both replies. For a change in a coherent
function the relevant estimate is~\eqref{eq:query}.

\item A binary Toeplitz matrix of shape $a$ by $b'$ has $a+b'-1$ independent fair bits indexed by
diagonal, in order of increasing row minus column. In multiplying a nonzero vector, its
first set bit selects a fresh diagonal in each row; subsequent columns have smaller
diagonal indices. Thus the product is uniform. Adding an independent uniform offset makes
the two outputs on any distinct inputs jointly uniform. All these operations are binary.
\end{itemize}

Only residues with unsigned representative in $[q/4,3q/4)$ round to one; all others round to zero.
Triangular noise at scale $A$ is the difference between two independent uniform draws from
$[0,A)\cap\mathbb Z$. Loops traverse indices in increasing order and tuples follow the order shown. The
expansion $[Z]$ stacks the bits down each column of a matrix with $j$ rows. In particular, for $G_j=I_j\otimes(1,2,\ldots,2^{w-1})$
we have $G_j[Z]=Z$.

Independent errors $e$ satisfy, in any fixed nonzero real direction $v_0$,
\[
 \Pr(|v_0^\top e|\ge z)\le 2\exp(-z^2/(T_e\|v_0\|_2^2)).
\]
The single-error moment generating function is $\cosh(\lambda/2)^{2T_e}\le\exp(T_e\lambda^2/4)$. Independence gives the product bound,
which we optimize in the exponential parameter. A $1/2$-net on the sphere in $m'$ dimensions
needs at most $5^{m'}$ points by packing balls of radius $1/4$. The event $\|e\|_2>16s(m'T_e)$ forces a projection onto
this net of magnitude greater than $8s(m'T_e)$. A union bound gives probability at most $2\cdot5^{m'}e^{-64m'}\le X^{-128}$ for $m'\ge 65D$. Now
fix a bit string $m_\mathrm{bit}$ of length $h$ independently of a $p$-by-$h$ matrix $Z$ whose entries are
independent differences of two independent fair bits. The coordinates of $Z m_\mathrm{bit}$ are independent
centered binomials with parameter equal to the weight of $m_\mathrm{bit}$. Bounding that parameter by $h$
in the same argument, now in dimension $p$, gives $\Pr(\|Zm_\mathrm{bit}\|_2>\rho)\le X^{-128}$.

\section{What a receiver retains at one index}\label{sec:single}

A \emph{receiver} in this section holds the key for one index of~\secref{index}. Of two
slots only one needs to survive in the form of a private decoding vector. The difficulty
is to check consistency with the other slot without sending a proof. To bind the context
to both slots, the one-time signature hashes with $\mathsf H^*$ the encoded associated data followed
by the entire unsigned ciphertext body. We call this concatenation the \emph{signed
input}.

\subsection{Slots and hashes}\label{sec:slots}

A fair bit $\sigma$ selects the slot to retain. Slot $\sigma$ starts with the certified prefix
\[
 S_\sigma=[W\mid G_d-WT_0]
\]
where $W$ is uniform of shape $d\times a_0$ and $T_0$ is an independent uniform binary matrix of shape $a_0\times g_0$.
The other slot has an independently uniform prefix of the same dimensions. In
each slot $j=0,1$ an independent uniform binary vector $r_j$ of length $m-1$ determines the final
column:
\[
 A_j=[S_j\mid u_d-S_jr_j],\qquad v_j=(r_j,1),\qquad
 A_jv_j=u_d,\qquad A=\operatorname{diag}(A_0,A_1),
\]
with $u_d$ the last coordinate vector. Key generation erases $T_0,r_{1-\sigma}$. Hiding $T_0$ lets us replace the
certified prefix by a uniform one at TV cost at most $g_0\delta$. Once the prefix is uniform, hiding
its binary vector lets us replace the final column at cost at most $\delta$. We write $\alpha=(g_0+1)\delta$. The two
applications of~\secref{distributions} need $a_0\ge g_0+64D$ and $m-1\ge g_0+64D$ respectively; the prefix replacement
leaves the hidden vector's entries independent.

The rank of a certified prefix modulo two is $d$ because its columns generate $G_d$. Given a
word $S_j^\top s_j+e$ with $|e_i|<C$, adding $T_0^\top$ times the first block to the second leaves $G_d^\top s_j$ up to error at most
$(a_0+1)C<q/4$. Rounding at the largest power of two reveals each coordinate's least significant bit.
Descending through the powers, we subtract the contribution of the bits already recovered
before rounding for the next one. This proves uniqueness. In particular, if the prefix
word lies inside the error box, zero is already an explanation, forcing $s_j=0$ in any valid
explanation.

For authentication, independent uniform matrices $M_s\in\mathbb Z_q^{n\times H}$, $1\le s\le r$, define the following hash on $H$
bits:
\[
 \mathsf H(x)=\operatorname{bits}(M_1x)\|\cdots\|\operatorname{bits}(M_rx).
\]
A fixed width below $H$ calls for zeros on the right. For variable strings a terminal one
followed by just enough zeros completes the last block of $H-h-1$ bits. The iterated hash starts
at zero and hashes, in order, the current digest, a flag for the first block and the block
itself. We denote its output by $\mathsf H^*$. If distinct messages have the same output, tracing the
last inputs backwards must reveal a collision in the base hash. Otherwise the flags would
force the same number of blocks and injective padding would identify the strings.
Subtracting the colliding inputs gives a single nonzero signed vector in the kernel of
every $M_s$.

The ephemeral key $V$ publishes $2h$ hashes of independent uniform $H$-bit strings $X_{a,c}$ indexed by $a=1,\ldots,h$
and $c=0,1$. A signature opens the $h$ strings selected bitwise by $\mathsf H^*(\text{signed input})$. The verifier checks both the
sizes and the public digests of the openings.

\subsection{Authenticating a column with a short label}\label{sec:columns}

To leave the low bits free we enlarge each point of a set $A'$ of integral $p$-vectors to a
binary cell, writing $\mathcal C(A')=\{2a+\epsilon:a\in
A',\epsilon\in\{0,1\}^p\}$. Sampling and issuance will use different regions:
\[
 \mathcal Z=\mathcal C(\{a:\|a\|_2\le R_0\}),\qquad
 \mathcal X=\mathcal C(\{a:\|a\|_2\le R_0-\rho,\ a_i\in\mathcal I_{P/2}\ \forall i\}).
\]
The cell indices $a$ lie in $\mathbb Z^p$, so the smaller region satisfies $\mathcal X\subseteq\mathcal I_P^p$.

For a preimage $z$ the sampler orders the high vectors of $\mathcal Z$ lexicographically. It computes
their number $N_0$ and the counts for each prefix from
\[
 N(0,t)=1\ (t\ge0),\qquad
 N(i,t)=\sum_{z'=-\lfloor\sqrt t\rfloor}^{\lfloor\sqrt t\rfloor} N(i-1,t-(z')^2),
 \qquad N_0=N(p,R_0^2).
\]
Polynomial growth of $R_0$ bounds both the table size and the bit length of its entries by
polynomials. From $128D$ independent strings of $\operatorname{cl}(N_0)$ bits the sampler selects the first zero-based
index less than $N_0$. If all fail, the high vector is zero. Otherwise subtracting the counts
of preceding prefixes recovers the selected vector. In either case fresh independent low
bits give $z=2a+\epsilon$. This guarantees membership in $\mathcal Z$ and exact uniformity of the low bits. Only
total failure can cost TV distance, at most $X^{-128}$, relative to uniform on $\mathcal Z$. Key generation
and every efficient simulator follow this same fixed-length sampling rule.

Copy $s$ has an independent uniform $F_s\in\mathbb Z_q^{n\times p}$ and an independent matrix $Z_s\in\{-1,0,1\}^{p\times h}$. Each entry of the latter
is the difference of two fair bits, all bits independent. The public pair is $F_s,B_s=F_s Z_s$. For each
new label the sampler generates $B_c$ independent columns in each copy:
\[
 U_{s,a}=F_s z_{s,a},\qquad 0\le a<B_c .
\]
In copy $s$ the $D$-bit encoding of each column, right-padded to $h$ bits, occupies one leaf of
a complete ordered binary tree of height $I$. An internal node hashes its two children in
order with $\mathsf H$ and the prescribed padding. Concatenating the $r$ roots gives a label of $rh$
bits. One such label becomes the public root of the outer authentication tree of depth $J$.
Key generation discards all preimages, the inner trees and $Z_s$.

For digest $m'\in\{0,1\}^h$, a record lists, in each copy $s$, an index of $I$ bits, a column of $D$ bits
denoted by $U$, and $x\in\mathcal I_P^p$. Each coordinate uses the unsigned representation of $x_i+P$ in $\log(2P)$ bits. The
remaining fields give the sibling and claimed parent (each $h$ bits) at successive levels
from leaf to root. The required relation is
\begin{equation*}\tag{record}\label{eq:record}
                         F_s x+B_s m'=U .
\end{equation*}
The verifier hashes upwards from the padded column. The index bits, least significant
first, give the current node's side at each level. Every parent must match its claim and
the final parent must match the label root for this copy. If the submitted column differs
from the indexed leaf, the first common parent above a difference witnesses a base
collision. For $x$ the verifier checks only the coordinate box, not membership in the
smaller set $\mathcal X$ used to sample paths in the proof.

\subsection{Affine verification on bits}\label{sec:affine}

An authentication path encodes $J$ directions followed by $J$ ordered pairs of child labels
and $J+1$ records. Beginning at the public root, the verifier authenticates the digest of each
child pair before descending in the specified direction (zero means left). At the leaf the
authenticated value is $\mathsf
H^*(V)$. The augmented path appends the $J$ internal digests and then the
gate and carry bits. Within a family the ordering runs by level, copy, inner height,
coordinate and bit whenever applicable.

\begin{itemize}
\item Each bit of a nonroot target label needs two ANDs, one for each child bit with its
direction literal. Ordering the two nodes at an inner step costs four ANDs per position,
two for each output bit. Each selected bit is a sum of mutually exclusive outputs. For
inputs $a_1,a_2$, the path supplies the gate value $z$ and slack $z'$ subject to the integer identity
$a_1+a_2-2z-z'=0$. This enforces $z=a_1a_2$ and uniquely determines the slack. The running input comes either from
the supplied strings or from the padded column. Matching the required roots adds $(J+1)rh$ bit
equalities.

\item The modular rows check, in sequence, $J$ internal digests, $(J+1)rI$ parent digests in the
inner trees and $(J+1)r$ instances of~\eqref{eq:record}. A digest takes $rn$ rows
and~\eqref{eq:record} takes $n$ per copy. We expand into bits, absorb constants (including
the offset for $x$) and represent coefficients by unsigned residues. A row contains at most
$B$ terms counting its constant: multiplexing an ordered pair of $h$-bit strings needs at most
$4h$ terms, while a pair of labels needs $2rh$. Both fit within $H$. The final leaf digest is
public.

\item For a modular equation $\sum_i a_i x_i=0\bmod q$, a constant may appear with $x_i=1$. The augmented path supplies
$w$ carries, each of width $u$, beginning at the low plane. With $d_0=0$ the integer constraints are
\[
             d_j+\sum_i \mathrm{bit}_j(a_i)x_i-2d_{j+1}=0,\qquad 0\le j<w .
\]
A valid modular equation determines each carry by exact division and bounds it by $B$. The
final carry may be nonzero. Summing the planes with their binary weights recovers the
modular equation.
\end{itemize}

Direction gates precede record gates. In an ordered pair the left output comes first;
within either output the term for the current node precedes the sibling term. Gate
constraints precede root constraints and then carry constraints, with zero padding to $j_0v'$
entries. The resulting left sides $a(\pi)$ are affine over the integers in $b$ path bits. Their
common zeros are precisely the valid augmented paths. Only the $h$-bit digest of the
verification key enters these forms. Each form has magnitude at most $8B$ even on invalid
strings, since $2^u\le2B$. Counting $G$ gates with two bits apiece and $c_\mathrm{mod}wu$ carry bits
gives~\eqref{eq:dimensions}.

\subsection{Private tag and public projection key}\label{sec:projection}

The private reader has $\theta\gets\mathbb Z_q^n$ with $\xi=\mathrm{bits}(\theta)$. For a tag $(V,U,y)$, the matrix $U$ has shape $b\times n$ and $y$ has length $b$.
The reader rounds componentwise to obtain $\pi=\mathrm{round}(y-U\theta)$. An \emph{exceptional} tag is one for which $a(\pi)=0$.

For $i=1,\ldots,D$ the mask $R_i$ has shape $M_0\times vw$. Each entry is a difference of two fair bits,
with independent draws throughout. The public projection for this bit is
\begin{equation*}\tag{projection}\label{eq:projection}
                         Y_i=AR_i+\xi_i G_v .
\end{equation*}
The key also publishes $D$ independent polynomial seeds (\secref{evaluation}). Thus the
public key is
\[
 (A_0,A_1,(M_s,F_s,B_s)_s,U_\mathrm{root},(Y_i)_i,\text{seeds}),
\]
where $U_\mathrm{root}$ denotes the label from~\secref{columns}. Besides a copy of this public key, the
receiver stores $\sigma,r_\sigma,\theta,(R_i)_i$. A ternary entry occupies two bits after incrementing by one. The erased
values play no part in decryption. Before decoding, the receiver checks syntax, the
retained vector's length and binary form, the ternary entries, the equation for the
retained slot and~\eqref{eq:projection}. None of these tests needs the hidden
certification.

\subsection{Encoding a failed path equation}\label{sec:code}

Every required binary extension has degree a power of two. We fix the representation by
iterating quadratic extensions from $\mathbb F_2$ with trace-one element $a=1$. At one step we adjoin a
root $z$ of $X^2+X+a$. The next trace-one element is $az$. Indeed $x^2+x$ always has absolute trace zero in
the old field, proving irreducibility. The conjugates of $z$ add to one, so the trace of $az$
in the extension equals the old trace of $a$. In degree $f$ the absolute trace is $\sum_{j=0}^{f-1}x^{2^j}$; pairing
summands one old degree apart gives the trace of the conjugate sum. Each new basis lists
the previous basis and then its products with $z$. This fixes polynomial-time arithmetic
even at degree $v'$.

Each block $a_\mathrm{grp}\in\mathbb Z^{v'}$ of equations now determines an \emph{integer} matrix
\[
      L(a_\mathrm{grp})=\sum_i (a_\mathrm{grp})_i L_i
\]
where $L_i$ lifts multiplication by basis vector $i$ in $\mathbb F_{2^{v'}}$ from binary entries to integers. For $a_\mathrm{grp}\ne0$
let $2^\gamma$ be the greatest power of two common to all entries of the block. Then $L(a_\mathrm{grp})/2^\gamma$ reduces
modulo two to multiplication by a nonzero field element: its coefficients are the parities
of the divided entries. The determinant is odd, giving invertibility at every power-of-two
modulus. The bound on the forms gives $2^\gamma\le 8B$.

Our binary generator $D_c$ has dimensions $v'\times l_c$. Its transpose encodes $v'$ bits as polynomial
coefficients of degree less than $v'$ in $\mathbb F_{2^{f_c}}$. The symbols are evaluations at the first $4v'$
distinct points in binary order, expanded back into bits. This binary linear map corrects
$v'$ erroneous \emph{bits} because they spoil no more than that many symbols. The decoder
looks for a monic polynomial of degree $v'$ called $P_1$ and a polynomial $P_2$ of degree less than $2v'$
such that $P_2(x)=P_1(x)y_x$ at every received point. One solution puts all error locations among the roots
of $P_1$ and fills out its degree. Agreement on at least $3v'$ good points then forces $P_2=P_1 P_\mathrm{sent}$ for every
solution by degree. The decoder divides, checks the coefficients and error count, and
rejects any failure. A fixed pivot order makes this a deterministic partial decoder even
off the promised inputs.

Writing $J_v$ for the $v'\times v$ padding map that appends zeros, we assign each group the $v\times l_c w$ matrix
\[
                   J_v^\top L(a_\mathrm{grp})D_c G_{l_c}
\]
over the residues modulo $q$. Horizontal concatenation gives
\[
             B(\pi)=B^{(0)}+\sum_{\lambda=1}^b \pi_\lambda B^{(\lambda)} .
\]
By~\secref{affine} this dependence is affine and a valid path gives $B(\pi)=0$. The matrices here
have $v$ rows by $o$ columns; multiplication treats the binary factors as residue matrices.

\subsection{Public evaluation and the private lift}\label{sec:evaluation}

For each layer $i=1,\ldots,D$, a public seed of length $2P_0 f_s$ supplies independent uniform
coefficients for a polynomial of degree less than $2P_0$ over $\mathbb F_{2^{f_s}}$. The triples $(\lambda,\text{row},\text{column})\in\{1,\dots,b\}\times\{1,\dots,v\}\times\{1,\dots,o\}$ index distinct evaluation points in
lexicographic order. Reading the first $w$ bits of each evaluation gives the $v\times o$ shift matrix
for bit $\lambda$, denoted by $Z_{i,\lambda}^\mathrm{sh}$. Interpolation gives joint uniformity at any set of at most $2P_0$
distinct points in that layer. All states for the same bit and layer share the shift.

For bit $\lambda$ an accumulator initialized to $y_\lambda$ reads $\xi$ once in the prescribed order. At each
one it subtracts the corresponding weighted entry of $U$. Rounding the final accumulator
yields $\pi_\lambda$. The program has $D$ layers of $q$ states each. A public evaluator works backwards
over \emph{all} states. At a terminal state rounding to $b'$ it assigns $b' B^{(\lambda)}$ and the private
lift is zero. At bit $i$, given public child values $Y^0,Y^1$ and private lifts $R^0,R^1$, the two
recursions are
\begin{equation*}\tag{recursion}\label{eq:recursion}
\begin{aligned}
 K_{i,\lambda}&=[Y^1-Y^0+Z_{i,\lambda}^\mathrm{sh}]-[Z_{i,\lambda}^\mathrm{sh}],\\
 Y&=Y^0+Y_i K_{i,\lambda},\qquad R=R^{\xi_i}+R_i K_{i,\lambda}.
\end{aligned}
\end{equation*}
The digit differences and the lift are integral; public values are residues. The public
output adds $B^{(0)}$ to the sum at the start states. For the private computation, $K$ stacks, layer
by layer, the sums over $\lambda$ of the matrices in~\eqref{eq:recursion} along the selected paths
alone. With $\mathcal B=[R_1|\cdots|R_D]$ we obtain
\begin{equation*}\tag{lift}\label{eq:lift}
         R=\mathcal B K,\qquad Y=AR+B(\pi)\pmod q,\qquad
         K\in[-b,b]^{\Lambda\times o}.
\end{equation*}
Indeed, $G_vK_{i,\lambda}=Y^1-Y^0$ makes~\eqref{eq:projection} select the prescribed child up to the stated mask.
Each bit contributes just one path to the lift. Thus the public evaluator need not know $\xi$;
the receiver can reconstruct the chosen states from the public tables. Both computations
are polynomial because even the state count $q$ is polynomial.

\subsection{Recovery from a nonzero block}\label{sec:recovery}

A failed path equation can reveal both slot secrets to the decoder. Suppose $a(\pi)\ne0$, both slots
have linearly independent rows modulo two and the lift satisfies $\|R\|\le R_*$ in Euclidean operator norm. The
last test is exact: positive semidefiniteness of $R_*^2 I-R^\top R$ over the rationals can be decided in
polynomial time by symmetric elimination with checks at zero pivots. For stacked secret $s=(s_0;s_1)$
consider the words
\[
        c_\mathrm{dat}=A^\top s+e,\qquad h_0=Y^\top s+\zeta,
        \qquad |e_i|<C,\quad |\zeta_i|<E.
\]
In the first nonzero equation group, $h_0-R^\top c_\mathrm{dat}$ equals
\[
       G_{l_c}^\top D_c^\top z+\zeta_\mathrm{group}-(R^\top e)_\mathrm{group},
                 \qquad z=L(a_\mathrm{grp})^\top J_v s .
\]
In any one power plane at most $v'$ positions can have error of magnitude at least $q/4$.
Otherwise $(q/4-E)\sqrt{v'}> R_* C\sqrt{M_0}$ by~\eqref{eq:requirements} would contradict $\|R^\top
e\|_2\le R_* C\sqrt{M_0}$. The decoder begins with the
largest power and removes the contribution of the low bits of $z$ as they become known. At
each plane rounding gives the binary encoding of the next bits of $z$ with at most $v'$ errors.
The decoder of~\secref{code} therefore recovers $z$ modulo $q$.

The decoder checks that $z$ is divisible by $2^\gamma$ and inverts the transpose of $L(a_\mathrm{grp})/2^\gamma$ modulo $q/2^\gamma$. This
gives $J_v s$ modulo $q/2^\gamma$. When $\gamma>0$, let $s'$ lift the first $v$ coordinates. Then $c_\mathrm{dat}-A^\top s'$ differs from a
multiple of $q/2^\gamma$ by an error of magnitude strictly below $C<q/(2\cdot 2^\gamma)$. After rounding to the nearest
multiple, the decoder solves for the remaining high bits of $s$ with an odd-determinant
minor of $A$ modulo $2^\gamma$. Full row rank over the binary field guarantees such a minor;
elimination selects the first independent columns. Fixed tie rules, rejection on
inconsistency and a final check of all residuals make decryption deterministic. It
recovers every honest explanation within both boxes.

\subsection{Encryption and decryption}\label{sec:crypt}

For message length $\ell\ge1$, the sender generates the one-time key from~\secref{slots}, samples $U,y$
independently and uniformly, and evaluates $Y$ in public. The two independent uniform
strings $b_0,b_1$ have length $u_\ell=8(16D+\ell)$. At each position, with $b'_j$ the current bit in its slot, the sender
draws fresh uniform $s_j\in\mathbb Z_q^d$ and independent triangular noises of scale $C$ for $e_j$ and scale $E$ for
$\zeta$. The transmitted words are
\begin{equation*}\tag{encryption}\label{eq:encryption}
 c_j=A_j^\top s_j+e_j,\qquad z_j=u_d^\top s_j+\Delta b'_j,\qquad
 h_0=Y^\top(s_0;s_1)+\zeta .
\end{equation*}
Here $e_j$ has length $m$ and $\zeta$ length $o$. Each tuple is ordered as $c_0,z_0,c_1,z_1,h_0$, where $c_j$ denotes a word.
The sender samples independent uniform binary Toeplitz matrices $D_j$ of dimensions $\ell\times u_\ell$ and
lists the diagonals by increasing row minus column. The binary pads give $p_j=\mu\oplus D_j b_j$. In order, the
body contains $1^\ell0$, $(V,U,y)$, every tuple and $(D_0,p_0,D_1,p_1)$. The openings for the signed input follow the body.
Associated data travel separately. Noncanonical encodings, missing bits and extra bits all
cause rejection.

After checking the key, body syntax and signature, the receiver can read the retained bit
directly in every repetition. If all of the first $m-1$ coordinates of $c_\sigma$ have magnitude less
than $C$, it rounds $z_\sigma$ alone. In all other cases it rounds $z_\sigma-v_\sigma^\top c_\sigma$. The resulting string $\widehat b_\sigma$ gives
the direct plaintext $p_\sigma\oplus D_\sigma\widehat b_\sigma$.

The receiver also computes~\eqref{eq:lift}. The common checks and direct answer alone
suffice in \emph{any} of these cases:

\begin{itemize}
\item $a(\pi)=0$.

\item The rows of either slot are linearly dependent modulo two.

\item $\|R\|>R_*$.
\end{itemize}

Outside these cases the receiver runs~\secref{recovery} on every repetition. Both data
boxes and the joint box in~\eqref{eq:encryption} must hold exactly. Each $z_j-u_d^\top s_j$ must be zero or
$\Delta$. The retained bits must match the direct decoding and both plaintexts must equal the
direct answer. Any discrepancy causes rejection; otherwise the receiver returns the direct
answer.

\paragraph{Perfect correctness.}

For an honest word, \secref{slots} justifies reading the bit without subtraction in the
small-prefix case. In the other case $|v_\sigma^\top e_\sigma|\le mC$, and the strict inequality $1+mC<q/4$ leaves room for the
displacement by one in $\Delta$. The direct answer is therefore correct on every tape. Whenever
the decoder asks for more checks, the hypotheses of~\secref{recovery} already hold. No
key, public seed, path or noise tape is excluded.

For fixed coins the map is deterministic. The tape begins with the ephemeral strings, $U,y$,
both bit strings and both Toeplitz seeds, followed in each repetition by $s_0,s_1,e_0,e_1,\zeta$ in that order.
Each triangular sample consumes its first uniform draw before its second.

\paragraph{Bit costs.}

The public length is $L_\mathrm{pk}=w(2dm+rn(H+p+h)+Dv^2w)+rh+2DP_0f_s$. In order the summands account for the two slots, hash and record
matrices, $D$ projections, the root label and the polynomial seeds. The secret state adds $1+(m-1)+D+2M_0\Lambda$
bits to the public copy. Each size is $\widetilde O(n^3)$. The exact ciphertext length is
\[
 L_\mathrm{ct}(\ell)=(\ell+1)+2h^2+b(n+1)w+
 u_\ell(2m+2+o)w+2(\nu_\ell+\ell)+hH
\]
bits, or $\widetilde O(n^2+n\ell)$. This includes the tag matrix and all $u_\ell$ joint words. The path never appears in
the clear. The scheme needs neither a separate nonce nor a probe of public-key bits. In
particular the proof compares signed inputs exactly, even if ephemeral verification keys
recur.

\paragraph{Canonical comparison.}

For the proof suppose both prefixes are certified. An exposed receiver still answers by
actual decryption. At an unexposed receiver the canonical decoder retains the syntax, log
and signature checks, but uses the two certifications for every tag. It checks all
residual boxes of~\eqref{eq:encryption}, the bit encodings and agreement of the
plaintexts. It needs no selector, secret tag reader or private masks.

At any nonexceptional tag satisfying $\|R\|\le R_*$, the decoders agree pointwise, including on
refusals. Acceptance by either implies the residual bounds. Both slots have full rank, so
uniqueness in~\secref{slots} forces the procedure of~\secref{recovery} and the retained
decoder to agree. The private key equations omitted by the canonical check on unopened
indices hold by construction at the certified endpoints.

\section{Controlling the private lift before disclosure}\label{sec:fallback}

A receiver publishes projections of precisely the masks that determine its lift. Thus a
tag chosen after publication need not be independent of those masks. We first bound the
public recursion simultaneously for all inputs. For the private matrix we will need a
different argument, valid only up to disclosure.

Unsubscripted norms here are real Euclidean operator norms. For a real matrix of shape $a_1\times a_2$
we can bound its norm by twice the largest absolute bilinear value on a pair of $1/4$-nets on
the unit spheres, of cardinalities at most $9^{a_1},9^{a_2}$. Indeed, maximal separated sets give nets.
Disjoint balls of radius $1/8$ fit inside the ball of radius $9/8$, giving the counts.
Approximating the two maximizing vectors in turn loses at most half the norm.

\subsection{Simultaneous control of the public recursion}\label{sec:uniform}

Over the seeds of one receiver, the following event has probability at least $1-2^{-P_0}$:
\[
                     \|K\|\le K_*\quad\text{for all tags and secrets}.
\]
We condition on the nonseed inputs, in particular $Y_i$, the leaf digest, $U,y$ and the secret
bits, and fix unit vectors $z\in\mathbb R^\Lambda,x\in\mathbb R^o$. Revealing the seeds backwards from layer $D$ has one
advantage. At layer $i$ the children of every selected state already have fixed values: they
depend only on deeper layers. The scan inputs alone specify which state is selected. For a
triple $(\lambda,a_1,j)$ the corresponding term in $z^\top Kx$ involves $w$ digit differences from a single uniform
shift. Translation preserves the mean, so the term is centered and has absolute value at
most
\[
     A_{\lambda,i,a_1,j}=\sqrt w\,\|z_{i,a_1,\cdot}\|_2\, |x_j|.
\]
Summing the squares over triples and layers gives $bw$. Reusing a shift across states does
not duplicate any term: each program visits only one state at that layer.

Write $X_i$ for the sum at one layer and $\sigma_i^2$ for the sum of the squared bounds there. A zero
bound makes the entire contribution zero. Up to degree $2P_0$ the conditional moments agree
with the independent-shift model. In that model each centered term in $[-A,A]$ has exponential
moment at $\lambda'$ bounded by $\exp((\lambda')^2 A^2/2)$, by convexity and the expansion of $\cosh$. Optimizing the product
bound gives the two-sided tail $2\exp(-z'^2/(2\sigma_i^2))$. We integrate in the independent model and transfer only
the resulting moments:
\[
 \mathbb E(|X_i|^{2j}\mid\text{deeper layers})\le 2(2\sigma_i^2)^j j!,
                         \qquad 1\le j\le P_0 .
\]
For the analysis alone, zeroing $X_i$ on $|X_i|>4\sigma_i\sqrt{P_0}$ gives $X'_i$. The moment bound with $j=P_0$ and Markov's
inequality put the probability of any such change in this layer at most $4^{-P_0}$. For a threshold
$z'\le4\sigma_i\sqrt{P_0}$, the choice $j=\lfloor z'^2/(16\sigma_i^2)\rfloor$, when positive, bounds the tail by $2\cdot
8^{-j}\le4^{-j}$. For zero order the trivial bound one
suffices. Thus the conditional tail of $|X'_i|$ is bounded by $4\exp(-z'^2/(16\sigma_i^2))$ throughout $z'\ge0$, including beyond
truncation. Integration yields $\mathbb
E[\exp((X'_i)^2/(32\sigma_i^2))\mid\text{deeper layers}]\le5$.

Since $\lambda' X'_i\le (X'_i)^2/(32\sigma_i^2)+8(\lambda')^2\sigma_i^2$, successive conditioning bounds the exponential moment of the truncated sum by $5^D\exp(8(\lambda')^2bw)$.
Optimizing, then allowing for every truncation, bounds the probability that the original
bilinear form exceeds $16\sqrt{bwP_0}$ in absolute value by
\[
                  2\cdot5^D e^{-8P_0}+D4^{-P_0}.
\]
Counting both nets, all choices of $U,y$, the possible leaf digests and the secrets
contributes a factor of at most $9^{\Lambda+o}2^{B_0}\le2^{0.8P_0}$. The resulting probability is bounded by $2^{-P_0}$ because $P_0\ge128$ and
$D\le P_0/4$. This union bound uses independence of the seeds from the rest of the key, never
independence of the paths selected by different tags.

\subsection{A query chosen using the public projections}\label{sec:projections}

For one receiver let both slots be certified, with their prefix tapes privately available.
A channel may select one tag or abstain. It can use the public data, certification tapes,
selector, $\theta$, path data and independent coins. Its only access to $\mathcal B$ is through the
published projections. This includes adaptive quantum computation with a hypothetical
final measurement of one address. Writing $\delta_R=\tfrac12
2^{(g_0+2l-a_0)/2}\le\delta$, we claim
\begin{equation*}\tag{norm}\label{eq:norm}
\begin{aligned}
 \Pr[\text{a tag is chosen and }\|R\|>R_*]&\le \epsilon_R,\\
 \epsilon_R&:=2^{-P_0}+o\,16^{-l}+4\Lambda\delta_R\,(oM_0\Lambda^2 b^2)^l .
\end{aligned}
\end{equation*}
The inequalities in~\eqref{eq:requirements} together with $P_0\ge128D$ bound the terms in order by $X^{-128},X^{-127},X^{-64}$.
In particular $\epsilon_R\le X^{-63}$.

The trace moment of order $l=32D$ will require only local resampling. For any fixed set
of at most $2l$ entries of $\mathcal B$, the joint law of those entries, the
public projections and the generating data just listed changes by at most $2\Lambda\delta_R$ in TV if the
projections become independent uniform arrays. To see this, consider either row half of
one projected column. Its first $a_0$ positions multiply the uniform block $W$ of the prefix.
We fix every second Bernoulli bit, both bits underlying each specified entry and every
contribution outside the remaining free first bits. There are still at least $a_0-2l\ge g_0+64D$ independent
fair bits. The bound $\delta_R$ follows from~\secref{distributions} for the corresponding columns
of $W$. We sum conditional distances over $2\Lambda$ halves. Translations may depend on $W$ since the
estimate averages over its original law, with the prefix tapes retained. Subsequent
computations see the projection arrays of their own experiment. An empty set of entries
gives the bound
\[
                   \beta=2\Lambda\delta_R
\]
on the public marginal. Comparing twice through uniform shows that independent resampling
of the indicated entries at the genuine public marginal costs at most $4\Lambda\delta_R$. This says nothing
about independence of the full mask conditional on its image.

For this estimate only, put $K=0$ on abstention or when $\|K\|>K_*$. The latter event costs at most $2^{-P_0}$
by~\secref{uniform}. We first study an independent matrix copy $\mathcal B'$ with fixed capped $K$ and
write $\mathsf T=\mathcal B' K$. A unit bilinear form in this product has independent centered summands whose
bounds have squared sum at most $K_*^2$. The two nets therefore give
\[
 \Pr[\|\mathsf T\|>z'K_*]\le2\cdot9^{M_0+o}\exp(-z'^2/8).
\]
Consequently $\|\mathsf T\|^2/(8K_*^2)$ is dominated in law by $4(M_0+o)$ plus a unit-mean exponential variable. The
triangle inequality in $L^l$ together with $(l!)^{1/l}\le l$ gives
\[
 \mathbb E\,\mathrm{tr}((\mathsf T^\top\mathsf T)^l)
 \le o\,(32 K_*^2(M_0+o+l))^l .
\]
For the original $\mathcal B$ the trace expansion contains at most $o^l M_0^l\Lambda^{2l}$ monomials. Each involves at most
$2l$ specified entries. The coefficient depends on public data and the chosen tag but has
magnitude at most $b^{2l}$, and the ternary monomial has magnitude at most one. A signed test of
magnitude at most one costs twice the TV distance. Summing the absolute changes under
termwise resampling adds at most $8\Lambda\delta_R(oM_0\Lambda^2
b^2)^l$ to the independent bound. Dividing by $R_*^{2l}\ge2$ is
valid since the trace dominates $\|\mathcal B K\|^{2l}$. The independent contribution after division by $R_*^{2l}$ is at
most $o16^{-l}$. This proves~\eqref{eq:norm} for adaptive choices. The degree restriction is what
permits the resampling; replacing the entire matrix at once would not follow from the
public marginal estimate.

\paragraph{Before disclosure.}

Consider a hypothetical measurement of the address at a fixed call number in the canonical
run. Its probability of finding an undisclosed index with excessive lift norm is at most
$N\epsilon_R$. Indeed, for each index we abstain if disclosure would precede the call. Before then
even path issuance (\secref{issuance}) uses the masks only via the public projections. The
claim follows by summing~\eqref{eq:norm} over indices. Once the key is disclosed both runs
decrypt with the actual algorithm.

\section{Which requests can distinguish the decoders?}\label{sec:issuance}

The lift estimate leaves exceptional tags. In the proof we issue authenticated paths to
the challenge ciphertexts. A request that passes the common checks must then either depart
from an issued record or account for a signature at its leaf. To quantify the remaining
cases we need the distribution of the first usable record, including the possibility that
there is none.

\subsection{Probability of a record}\label{sec:probability}

For a displacement $t'=Z_s m'$ satisfying $\|t'\|_2\le\rho$, the two sampling regions obey
\[
                \mathcal X+t'\subseteq\mathcal Z,\qquad
                \gamma=\frac{|\mathcal X|}{|\mathcal Z|}\ge3/4 .
\]
Indeed, if $x=2a+\epsilon$ then translation by $t'$ changes the high vector by $(t'+\epsilon-\epsilon')/2$, of length at most $(\rho+\sqrt p)/2\le\rho$. This
proves inclusion. To compare sizes we cancel the common number of low-bit choices and
center unit cubes at the integral high vectors. Their interiors are disjoint. The larger
collection fits in the ball of radius $R_0+\sqrt p$. Nearest-integer rounding shows that the smaller
collection covers the ball of radius $r_0=R_0-\rho-\sqrt p$ restricted to $\{|x_i|\le P/4\ \forall i\}$. Before this restriction the ratio
of volumes satisfies
\[
 (r_0/(R_0+\sqrt p))^p\ge 1-3p\rho/R_0=61/64.
\]
For any one coordinate the restriction removes a fraction at most
\[
  2\sqrt p\exp\big(-(p-1)(P/(4r_0))^2/2\big)
       \le 2\sqrt p\exp(-64\operatorname{cl}(8p)^2).
\]
To see this, the normalized cross sections are proportional to $(1-t^2)^{(p-1)/2}$ on $-1\le t\le1$. The integral of
this function is at least $1/\sqrt p$: on $|t|\le1/\sqrt p$ the function is at least $1/2$. Beyond the cutoff the
estimate $1-t^2\le e^{-t^2}$ applies, and a cutoff outside the ball removes nothing. Across $p$ coordinates
the total loss is less than $1/16$, as required.

\subsection{What the issuance table reveals}\label{sec:table}

Only the proof maintains a table. For each receiver it reserves the first $Q$ leaves at
depth $J$ in binary order and generates both children wherever a reserved path goes through
an internal node. Counting the roots gives at most $S_0=N(1+2JQ)$ positions, even when labels coincide:
positions never merge. The table keeps $Z_s$, the preimages of the labels and an independent
one-time key per reserved leaf. An internal issuer authenticates the digest of its ordered
children and a leaf authenticates the digest of its key. A sibling off the planned paths
contributes only its label columns and issues nothing. At a vertex authenticating $m'$, the
sampler in each copy accepts the first candidate satisfying
\[
                           x=z_{s,a}-Z_s m'\in\mathcal X
\]
in integer arithmetic. Its column and the genuine siblings and parents determine the
record. The path also includes the internal digests and the uniquely determined auxiliary bits.
The experiment aborts with output zero only on reaching a vertex where issuance failed.
Planning does not depend on which vertices the adversary visits. In particular, a vertex's
message comes from its children or its own ephemeral key, independently of $Z_s$ and of its
own preimages.

Coupling all preimages to uniform draws from $\mathcal Z$ costs at most
\[
        \Delta_\mathrm{draw}=S_0 r B_c X^{-128}.
\]
Under the uniform law the displacement is bad for a fixed vertex and copy with probability
at most $X^{-128}$ by~\secref{distributions}. Conditional on the message, matrices and good
displacement, the trials are independent with success probability $\gamma$. Including the
coupling cost, the actual probability of ever reaching a failure is at most
\[
        T_0'=\Delta_\mathrm{draw}+S_0 r\big(X^{-128}+4^{-B_c}\big).
\]

A challenge consumes the next leaf in that receiver's plan. Used records are marked
issued; the table stores the associated data and signed ciphertext at each consumed leaf.
Let $\pi_0$ denote this path with all its directions and digests as well as the gate bits and
carries. The issued tag satisfies
\begin{equation*}\tag{issued}\label{eq:issued}
             y=U\theta+\epsilon+(q/2)\pi_0,\qquad
             \epsilon\gets\chi^b .
\end{equation*}
The matrix $U$ is freshly uniform, and rounding recovers $\pi_0$ exactly. Other experiments use
uniform responses or an independent tag secret. Opening a receiver never releases the
private table. In the absence of a sampler the root still exists, but no vertex has issued
a record.

\paragraph{Table comparison.}

Consider the marginal that forgets the preimages but retains the matrices (including $Z_s$),
columns, labels, ephemeral keys and selected records or failure indicators. At TV cost
\[
              \Gamma=\Delta_\mathrm{draw}+S_0r X^{-128}+4S_0rB_c\delta
\]
we can sample this marginal with access to $Z_s$ only via $B_s$, except for preserving $Z_s$ itself.

After coupling to uniform draws, fix $F=F_s$ and denote by $\delta_{F,A'}$ the distance from uniform of $Fz$ for
$z$ uniform on $A'=\mathcal Z$ or $\mathcal X$. Averaged over $F$, each distance is bounded by $\delta$ by the cell estimate
in~\secref{distributions}. Under good displacement and conditional on success, $x$ is
uniform on $\mathcal X$ and the column equals $Fx+B_s m'$. Its law is within $\delta_{F,\mathcal Z}+\delta_{F,\mathcal X}$ of the unconditional column law
by comparison through uniform.

In the alternative experiment the column keeps its original law. An independent coin
declares success with probability $\gamma$. On success the experiment draws $x$ uniformly in $\mathcal X$
subject to~\eqref{eq:record}, using a fixed dummy on an empty fiber. Wherever true success
has positive mass, the conditional kernels agree. The success subdistributions thus differ
in half $\ell_1$ distance by at most $\gamma(\delta_{F,\mathcal
Z}+\delta_{F,\mathcal X})$. Subtracting from the same column marginal bounds the
failure contribution by the same amount.

Conditioning on all columns, keys and matrices fixes the messages and leaves a product of
conditional preimage laws on the fibers. We pay one for any bad displacement, with
expected cost at most $S_0r X^{-128}$. Otherwise the conditional distances add over candidates. A column
can occur in the message of its parent, so we cannot average it while conditioning on
every good displacement. Instead, for each nonnegative summand we drop all
good-displacement conditions except the candidate's own. Conditional on the matrices,
the candidate column is independent of the message at its vertex. The preceding estimate now applies. Summation followed by
the common choice of first successes and auxiliary bits proves the claim. Only the
analysis uses this sampler.

\subsection{The first discrepancy on a path}\label{sec:classification}

Both slots are certified. We compare actual and canonical decryption either on uniform
tags without a sampler or on tags from~\eqref{eq:issued} under the original secret. In the
former comparison the proof privately keeps the root columns and preimages. The two leaf
masks need not encode the same message. Norm failures at undisclosed receivers belong to
the residual set $\mathcal U$. For any other exceptional request there that passes the common checks
and escapes exact log exclusion, the following cases determine its classification.

\begin{enumerate}
\item The classifier follows the verified path from the receiver's root. At the first
unused vertex or the first issued vertex whose message differs from $m''$, it checks the
submitted columns against the indexed columns. A mismatch gives a base collision
by~\secref{columns}. If all match, each copy yields
\[
           v_s=z_{s,a_s}-x'_s-Z_s m'',\quad F_sv_s=0,\quad \|v_s\|_2\le U_* .
\]
If $v_s=0$ over the integers in even one copy, the address joins $\mathcal U$. Otherwise all $r$ relations
are nonzero. The length bound follows from $\|z_{s,a_s}\|_2\le2R_0+\sqrt p$, $\|x_s^\prime\|_2\le P\sqrt p$ and $\|Z_s
m^{\prime\prime}\|_2\le h\sqrt p$ for every query, together with $P\ge h$ and
$P\sqrt p\ge64R_0$.

\item At an issued internal node with matching digest, different children give a base
collision. Matching children allow descent. Thus the columns needed in the first case
always exist: they belong to the root or to a child of an issued node. At an issued leaf
with matching digest, a different verification key gives a collision on tracing $\mathsf H^*$
backwards. For the same key the comparison continues with the ciphertext stored at this
leaf.

\item Different signed inputs with the same digest collide. If their digests differ, the
first bit that changes identifies a previously unopened string. A different proposed
opening gives a collision, whereas an exact match places the address in $\mathcal U$. Finally, for
equal signed inputs the log exclusion forces different signatures, and the first unequal
opening yields a collision.
\end{enumerate}

A fixed ordering resolves ties. Each base collision supplies $v_s=x-x'\ne0$ simultaneously for all $M_s$,
with $\|v_s\|_2\le\sqrt H$. We call the cases supplying relations \emph{filtered}. Away from $\mathcal U$ and the
filtered addresses the decoders agree by~\secref{crypt}. At disclosed receivers both
algorithms use actual decryption. This polynomial-time classifier never reads a decision
response. Repeated labels, repeated verification keys and inputs across users require no
uniqueness assumption.

\subsection{Probability of the residual cases}\label{sec:residual}

For a canonical prefix ending just before any fixed decryption slot, the expected squared
weight of the query on $\mathcal U$ is at most
\[
 Z=N\epsilon_R+\Gamma+(S_0rB_c+Nrh)2^{D-p}+2NQh\,2^{h-H}.
\]
A hypothetical address measurement at that slot gives the interpretation
in~\eqref{eq:query}; every preceding query stays coherent. The estimate in~\secref{projections}
supplies the first term. For the other terms we may ignore the norm condition.

A uniform secret with $K_0$ possible values seen only through an image of size $K_1$ can be
guessed once with probability at most $K_1/K_0$. Indeed, conditional on independent auxiliary
data, all preimages of one image induce the same guess distribution. Their success
probabilities sum to at most one. This remains true if the procedure adaptively abstains.

\begin{itemize}
\item Until an ephemeral string is opened, only its digest is visible. We abstain if the
opening would come first. Earlier signing choices depend only on the signed input and
hashes, so the proposed opening is available before any comparison with the string. There
are $2NQh$ possible strings to consider.

\item Suppose a particular candidate at a fixed position has never been selected by this
slot. A modified sampler skips that candidate but keeps its column. On the histories in
question the original sampler either passed it over or never got to it. Induction over
classical histories therefore gives the same accessible state: canonical query unitaries
agree and future failures never cause an early abort. Removing the history restriction in
the modified run can only increase the mass of guesses. The skipped preimage now appears
solely through the column. Both the first discrepancy and the guess $x'_s+Z_s m''$ are available before
testing equality. We sum over $S_0rB_c$ candidates. Even for capped sampling, conditional on the
high vector the $p$ low bits are uniform and the image has at most $2^D$ possible values.

\item For a previously selected index at a vertex where the digest changes, a zero
relation implies the integer identity
\[
                 Z_s(m'-m'')=x'_s-x_s .
\]
One table comparison suffices for this entire union. The event depends on the address, the
first discrepancy, issued data and $Z_s$; it tests no other hidden preimage. For each copy and
column we abstain unless this column corresponds to the first bit difference. With the
other columns and this column's second Bernoulli vector fixed, the unknown vector has
coefficient $1$ or $-1$. The identity therefore specifies a single guess for the first $p$ fair
bits. In the comparison table only the column's image under $F_s$ can influence the
position, record and request. Neither the canonical decoder nor disclosure provides further
information. Each address has a unique first discrepancy, so summing over $Nrh$ columns gives
$\Gamma+Nrh\,2^{D-p}$.
\end{itemize}

\section{Comparing runs without reading the query}\label{sec:coherent}

A classical stopping rule~\cite{PW} would single out one request. For a quantum query,
even a private record of that request changes the experiment. On two equally weighted
addresses with phases $s_0,s_1\in\{-1,1\}$, a final Hadamard gives outcome zero with probability $(s_0+s_1)^2/4$. Measuring
the address or permanently copying it to an inaccessible register gives $1/2$ regardless of
the relative sign.

Nor can we regard successive queries as fresh trials: the same decision response inside
the oracle can influence the next address. We therefore arrange for each pointwise
estimate to face a prefix independent of the randomness it estimates. The argument below
applies both to the path comparison and to the outer signature.

\subsection{Hypotheses and reversible filters}\label{sec:filters}

Suppose two experiments have identical initial data and all operations in common except the
functions supplied at the $T$ query slots. For fixed local coins and history the two replies
are deterministic, efficiently computable, clean XOR functions $A,C$ (actual and reference). A
basis address, including history, is classified reversibly as common, residual, or filtered.
On common addresses the functions agree. In the reference experiment the mean residual weight
at each slot is at most $Z'$. For a filtered address a response-independent computation gives
$r$ distinct blocks $F_s$ from a public list of independent uniform matrices with $n$ rows,
and
\[
 F_s v_s=0\bmod q,\qquad v_s\in\mathbb Z^{\mathrm{cols}(F_s)}\setminus\{0\},\quad
 \|v_s\|_2\le U_* .
\]
Blocks from the list can be reused arbitrarily across queries. All other operations of the
game, including their controlled versions on classical histories, use no decision responses.
These hypotheses hold by~\secref{issuance} with blocks $M_s,F_s$ for all users, $Nr(H+p)$ rows
and $Z'=Z$. The classification is evaluated inside the oracle only. Extend it to unused
history encodings by treating them as common with both answers set to failure. On any
syntactically admitted extension, check the relation conditions before using a filter and
treat an unclassified discrepancy as residual. On the reference support~\secref{issuance}
already proves the classification exhaustive.

The list consists of transposed blocks of rows from the decision matrix. For the
corresponding response vector $y'$, the filter is
\[
 b_{y'}(a)=\prod_s {\bf1}\{-q/8\le \operatorname{center}_q(\langle v_s,y'_s\rangle)<q/8\}
\]
on filtered addresses, and zero elsewhere. Here $\operatorname{center}_q$ takes values in
$[-q/2,q/2)$ and $y'_s$ is the subvector for the selected
block. Fix a filtered address and condition on the matrices and local randomness independent
of the response coins. The two laws give the following bounds.

\begin{itemize}
\item Under LWE the probability of zero is at most $\epsilon=2r\exp(-256D)\le X^{-128}$. The
common secret term cancels in every block, and $q/8\ge16 U_*s(T_eD)$ in the scalar tail bound
of~\secref{distributions}.
\item Under uniform responses the probability of one is exactly $\tau=4^{-r}$. In a block the
image is uniform on multiples of the gcd of the coefficients and $q$, by the integer gcd
identity and equal fiber sizes. This power of two is at most $U_*<q/8$, so exactly a quarter
of the subgroup is in the half-open interval. The selected blocks are disjoint.
\end{itemize}

For a Boolean gate $B$ use $A$ on residual addresses \emph{at all times}, $A$ on filtered
addresses where $B=1$, and $C$ elsewhere. Denote the output probability by $p(B)$. The
implementation computes the classification, gate and selected answer in scratch, XORs once and
uncomputes. All tests can presample local tapes. Even an adaptively changing classifier is a
fixed function on the enlarged address space. For a classical transition based on a
decryption, the answer can be computed by this query followed by a common instrument. This
separates the gate from every other step.

For $j$ independently simulated uniform vectors, let $\mathcal G_j$ be the AND of their
filters. The empty conjunction $\mathcal G_0$ is one on all filtered addresses. Write
$\mathsf{acc}_j=\mathbb E p(\mathcal G_j)$ and use $D$ stages $j=0,\ldots,D-1$. Thus
$\mathsf{acc}_0$ is the actual acceptance probability, and
\begin{equation}\label{eq:stages}
 |\mathsf{acc}_D-\mathbb E p(0)|\le 2T\tau^{D/2},\qquad
 |\mathbb E p(0)-\Pr[C=1]|\le 2T\sqrt{Z'} .
\end{equation}
The first comparison takes prefixes with gate zero. A filtered address then has probability
$\tau^D$ of activating the independent AND, even conditional on the reference address and the
matrices. The second takes reference prefixes. In particular the residual estimate is never
applied to prefixes already changed by a gate. At stage zero an ordinary test runs the
simulation with the input filter. Its gap differs from $\mathsf{acc}_0-\mathsf{acc}_1$ by at
most $2T\sqrt\epsilon$ by~\eqref{eq:query} with the all-on prefix.

\subsection{A finite difference estimate including interference}\label{sec:interference}

Here $m$ counts samples locally, not the width of a slot. Conditional on the common data we
fix the entire gate $G'$, including its action at every history, \emph{before} sampling any
functions. The list is a prefix of an extendible i.i.d.\ family. Its first $j$ members
define $f(j)$; a difference of order $a$ needs at least $a$ members. Interpolation uses only the
first $M'=4096D^3$.

\begin{lemma}[Mixed differences of a coherent run]\label{lem:interference}
Write the enlarged query address as the tuple of time, history and the caller's address. A
controlled no-op acts identically in all variants. Condition on all data other than
independent random Boolean functions $b_1,\ldots,b_m$, identically distributed with pointwise
one probability at most $\rho_0$. No independence across addresses within one function is
assumed. Fix an additional gate $G'$, possibly history dependent. Let $f(k)$ be the expected
output probability using
\[
                  G'\wedge\bigvee_{i=1}^k b_i
\]
with empty OR false. For $a\ge1$ let $\Delta_{\!f}^a
f(0)=\sum_{j=0}^a(-1)^{a-j}\binom{a}{j}f(j)$. Then
\begin{equation}\label{eq:interference}
                 |\Delta_{\!f}^a f(0)|\le (4T\sqrt{\rho_0})^a.
\end{equation}
\end{lemma}

\begin{proof}
The final probability contains products of amplitudes and their conjugates. To retain the
cross terms we attach a separate classical on/off switch to each of $a$ sampled functions.
Averaging the mixed difference at the all-off setting gives the stated difference. In the
purified run each probability is a matrix element with $T$ query factors on the ket, the
final effect and $T$ adjoints on the bra, interspersed with fixed contractions. The adjoints
occur only in the calculation; the reduction never runs the adversary backwards.

We order factors from the input ket towards the output bra, rightmost first. Telescoping in
one switch leaves it off in all factors acting before the differenced factor and on in
all later factors. Iterating over the switches gives at most $(2T)^a$ terms, assigning each switch to a single query
occurrence. At that occurrence the local factor has its assigned mixed difference, earlier
factors are independent of those functions, and later factors may use them. This follows
inductively from the two-term difference rule even for already differenced factors.

For $s>0$ assigned switches the local factor is, up to sign, the difference of the two reply
operators restricted to the filtered addresses where $G'=1$, all $s$ assigned functions are
one and the other enabled functions are zero. Indeed $\mathrm{OR}=1-\prod_i(1-b_i)$ on the
enabled set. The same formula holds for adjoints. On an incoming vector independent of the
fresh assigned functions, the conditional expected squared norm after this factor is bounded
by $4\rho_0^s$ times the incoming squared norm. To see this, resolve the incoming vector on
the address subspaces and sum their squared weights. The norm of the reply difference is at
most two. Undifferenced factors have norm at most one. Expose functions in order of their
assigned factors. This bounds the expected squared norm through each whole term by
$4^a\rho_0^a$. Cauchy--Schwarz for its matrix element and the term count
prove~\eqref{eq:interference}. In particular the calculation includes cross terms between
forward and adjoint occurrences.
\end{proof}

\subsection{Interpolation and signed sampling}\label{sec:interpolation}

For $j\ge1$ the functions $b_i$ of Lemma~\ref{lem:interference} are independent copies of $\mathcal G_j$, giving
$\rho_0\le\tau$. We compare two choices of the additional gate: the constant one and an independent
uniform filter. Averaging over the gate and common setup as well, write $F_j(k)$ for the
difference of the corresponding values $f(k)$. Thus
\[
              F_j(0)=0,\qquad F_j(1)=\mathsf{acc}_j-\mathsf{acc}_{j+1}.
\]
At any chosen $k$, one decision test uses the input filter in place of the additional gate and
samples the $k$ auxiliary functions locally. Its gap differs from $F_j(k)$ by at most
$2T\sqrt\epsilon$. In the LWE case compare with the constant-one extra gate, whose prefix
depends only on the matrices and the independent auxiliary coins. The uniform case is exact.
This uses the \emph{same} input filter over the entire OR. More explicitly, on a filtered
address $a$ the actual reply is selected precisely when
\[
 b_{y'}(a) \wedge \bigvee_{u'=1}^k\left(\bigwedge_{v'=1}^j b_{y_{u',v'}}(a)\right)=1,
\]
where the $y_{u',v'}$ are independent local uniform arrays fixed across the run. The empty-OR
value is needed only for analysis.

We interpolate on a sparse grid to control the absolute weight of the signed tests. Its
spacing and nodes are
\[
 L'=4096D,\qquad x_i=L'i^2\quad(1\le i\le D),\qquad M'=4096D^3.
\]
For each integer $0\le k\le M'$, the identity $f(k)=\sum_{a=0}^k\binom{k}{a}\Delta_{\!f}^a f(0)$ follows on exchanging the binomial sums and evaluating
$(1-1)^{k-j}$. Truncation at order $D$ leaves a polynomial in $k$ of degree no greater than $D$. It still
agrees at zero and one. The tail has absolute value at most the following bound
by~\eqref{eq:interference}:
\[
 \sum_{a>D}(4TM'2^{-r})^a\le X^{-32},
\]
since $2+J+\operatorname{cl}(M')+32\le r$. On the nodes $0,x_1,\ldots,x_D$ interpolate the
difference of the two truncations at one. The zero term vanishes and the remaining weights are
\[
 \lambda_i=\frac1{x_i}\prod_{1\le h'\le D,\ h'\ne i}\frac{1-x_{h'}}{x_i-x_{h'}},
\quad
 |\lambda_i|\le\frac{1}{L'i^2}\frac{2(D!)^2}{(D-i)!(D+i)!}
 \le\frac{2}{L'i^2}.
\]
The product bound follows by separating $|i^2-h'^2|$ into its two factors. Interpolation
follows because the cardinal polynomials have the specified values at $D+1$ distinct nodes.
Thus $\sum_i|\lambda_i|\le4/L'$ by summing $i^{-2}$ against the integral after its first term.
The two polynomials therefore yield
\[
 \left|\mathsf{acc}_j-\mathsf{acc}_{j+1}-\sum_i\lambda_i F_j(x_i)\right|\le (4/L')\,2X^{-32}.
\]

Each weight is rounded towards zero in units of $X^{-8}$. A negative coefficient calls for the
complement of the test's entire output. In either direction, including stage zero, the sum
of absolute weights satisfies
\[
      W_{\rm dec}\le1+(D-1)4/L'\le1+1/1024.
\]
The directed difference between actual and reference is bounded by the resulting signed sum of
gaps plus
\begin{equation}\label{eq:comparison}
 2T\sqrt{Z'}+
 (1+4D/L')\,2T\sqrt\epsilon+
 D(4/L')\,4X^{-32}+D^2X^{-8}+2T\tau^{D/2}
 \ \le\ 2T\sqrt{Z'}+ X^{-6}.
\end{equation}
Indeed summing $\mathsf{acc}_j-\mathsf{acc}_{j+1}$ telescopes. The first term is the residual
in~\eqref{eq:stages}, the second sums the response errors, and the third bounds interpolation.
Rounding contributes at most $D(D-1)X^{-8}$ since $|F_j(k)|\le1$. The last term is the other
error in~\eqref{eq:stages}. Here $D^2\le X$, $T\le X$, $r\ge32$ and $D\ge128$. This proves the
coherent comparison. Rational products and floors use polynomially many bits. At most $DM'$
local uniform response arrays are needed in one branch. They are fresh \emph{local uniforms},
never extra decision instances. The signed sum is sampled just once in~\secref{ledger}.

\section{Hiding the choice of retained slot}\label{sec:changes}

Until a receiver is challenged, the simulator must be ready to disclose its key.
We first arrange for challenge tags to carry valid paths. Only then can we change
the message in one slot while the other continues to decrypt. The two challenge sides meet
when the choice of slot can be deferred.

\subsection{Issuing a path for each challenge}\label{sec:real}

For a fixed challenge side $e\in\{0,1\}$ we certify the other prefix for every receiver at cost $Ng_0\delta$. The
estimate~\eqref{eq:comparison} now permits canonical decryption while tags remain uniform.
The private plan from~\secref{issuance} supplies fresh one-time keys and aborts on reached
failures at cost at most $T_0'$. Without the abort rule, drawing those keys in advance changes
no distribution: each key serves only its own leaf.

A single decision test changes the uniform responses to~\eqref{eq:issued} using a separate
independent secret for each receiver. Of its $Qb$ rows, the next $b$ supply $U$ at a challenge.
The test shifts that response block by $U v_i$ with one independent uniform $v_i$ per receiver as
in~\secref{distributions}. Both branches add the path offset. With LWE this gives a
consistent effective secret for all challenges of a receiver. With uniform responses, $y$
stays uniform conditional on both the past transcript and the path. The public projections
and disclosures still refer to the original secret. The test holds everything needed to
answer openings and implement canonical decryption.

It remains to identify the extra secret with the original one. In each of these two games
we temporarily substitute independent uniform arrays for the public projections at cost at
most $N\beta$ by~\secref{projections}. Conditional on these arrays, the key data and the
original secret, we retain the original mask law, fixing a rule on empty fibers. This is a statistical
comparison of joint laws, not an efficient sampling step.

In the two intermediate games the first disclosure or challenge determines which secret is
needed. Before either event the canonical decoder uses neither the private masks nor the
secret, so we can defer the conditional draws. At disclosure we draw the original secret
and masks identically on both sides and thereafter use actual decryption. At the first
challenge one uniform secret serves every path of that receiver, which can no longer be
disclosed. At each fixed history the entire read unitary agrees, even across exposed and
unexposed indices in superposition. Induction over classical outcomes thus gives identical
accessible states. Including restoration of the genuine projections costs $2N\beta$ in total. A
second application of~\eqref{eq:comparison} restores actual decryption, now on issued
tags.

\subsection{Changing the inactive slot}\label{sec:inactive}

The proof now stops with output zero on an issued challenge with $\|R\|>R_*$. At a certified
endpoint the probability cost is at most $NQ\epsilon_R$. Indeed, conditional on the other source data,
we can draw all possible tags (including their one-time verification keys) by receiver and
local leaf independently of the private masks. Even with adaptive access to actual
decryption a reached tag belongs to these $NQ$ possibilities. The bound~\eqref{eq:norm}
applies to each one without conditioning on reaching it. The same estimate pays for
removing the abort at the opposite certified endpoint. The simulator can recognize the
abort efficiently with its keys.

For each receiver we replace the full inactive matrix $A_{1-\sigma}$ by a uniform matrix, discarding
unused tapes. This costs $N\alpha$. All dependent data follow their usual conditional laws. One
decision test on $Nm$ rows then changes the inactive matrices to
\begin{equation*}\tag{inactive}\label{eq:inactive}
              A_j=\begin{bmatrix}
                     A'\\ \Delta^{-1}(\omega_i^\top A'+e_i^\top)
                   \end{bmatrix},\qquad j=1-\sigma,\quad
              A'\gets\mathbb Z_q^{n\times m},\quad e_i\gets\chi^m .
\end{equation*}
The inverse exists because $\Delta$ is odd. With the shifts from~\secref{distributions}, the test
needs only the retained key, $\theta$ and the masks to implement the abort, actual decryption and
full disclosure. This remains true if the inactive matrix loses rank. The test never needs
the new secret or error. Leaving the abort in place avoids applying~\eqref{eq:norm}
to~\eqref{eq:inactive}.

\subsection{\texorpdfstring{T\kern.01em ranslation}{Translation} and extraction}\label{sec:translation}

To change the inactive bit we must translate two noise vectors at once. For triangular
noise of scale $A$ the point mass for $|j|<A$ equals $(A-|j|)/A^2$. The squared $\ell_2$ distance between its square root
and the unit translate on the integers is
\[
 \frac{2}{A^2}\sum_{j=1}^A(\sqrt j-\sqrt{j-1})^2
          \le\frac{2(1+\ln A)}{A^2}.
\]
Telescoping bounds the norm for an integer shift $z$ by $|z|$ times the one-step norm. For
independent coordinates, square-root affinities multiply and belong to $[0,1]$, so the sum of
squared distances bounds the squared product distance. Cauchy--Schwarz bounds TV by this
norm. Passing to residues modulo $q$ cannot increase TV. At either scale $A=C,E$, the tests
in~\eqref{eq:requirements} ensure $\sqrt{2(1+\ln A)}\le 2w$.

With probability at least $1-\epsilon_\mathrm{slot}$, where $\epsilon_\mathrm{slot}=NX^{-128}$, every $e_i$ in~\eqref{eq:inactive} satisfies $\|e_i\|_2\le16s(mT_e)$
by~\secref{distributions}. On this event we condition on the persistent keys together with
the hidden data in~\eqref{eq:inactive}, an issued tag that passed the abort check and
the retained payload coins. The joint noises remain fresh. For this path the affine part
of~\eqref{eq:lift} is zero.

The vector $v_\mathrm{loss}=(-\omega_i,\Delta)$ satisfies $A_j^\top v_\mathrm{loss}=e_i$ and $u_d^\top v_\mathrm{loss}=\Delta$. When the inactive bit changes from zero to one, shifting
its uniform secret by $-v_\mathrm{loss}$ therefore preserves $z_j$. Restoring the two observed words requires
translations of the independent noises by $e_i$ and $R_{(j)}^\top e_i$, respectively, where $R_{(j)}$ denotes the
appropriate row block. Including the joint word, the TV distance between the bit
observations is at most
\[
       32w s(mT_e)\, (1/C+R_*/E)\le 1/16<1/4.
\]
Thus $C$ absorbs the Euclidean displacement of a word and $E$ absorbs its image under the
bounded lift.

With a fair prior, summing the larger mass at each observation gives optimal guessing
probability $(1+\mathrm{TV})/2\le5/8$. Conditional independence across repetitions lets us maximize the posterior
coordinatewise. Averaging the product bounds the expected largest atom by $(5/8)^{u_\ell}\le2^{-u_\ell/2}$. For a random
Toeplitz matrix the output difference on distinct inputs is uniform: in each row the first
differing column exposes a fresh diagonal while later columns refer to earlier indices.
The mean collision probability of the hashed posterior is thus at most $2^{-\ell}$ plus the
posterior collision probability, itself at most the largest atom. Subtracting $2^{-\ell}$, bounding
deviations by Cauchy--Schwarz and averaging by Jensen puts the inactive pad, jointly with
the observations and seed, within
\[
                   \tfrac12\sqrt{2^\ell 2^{-u_\ell/2}}\le\delta
\]
of an independent uniform pad, since the message length $\ell$ satisfies $\ell-u_\ell/2\le-64D$.

Comparing through that uniform pad costs at most $\epsilon_\mathrm{slot}+2Q\delta$ for switching all inactive masks to the
opposite message. We charge the persistent-key exception once. At a common classical
history the new payload coins are independent of the remaining adversary state. Both games
sign and log by the same rule and never disclose discarded payload coins. Contractivity
therefore lets us telescope the fixed-data estimate over calls.

A second decision test reverses~\eqref{eq:inactive}. Recertifying the inactive matrices
costs $N\alpha$, after which we can remove the norm abort at cost $NQ\epsilon_R$. At this point the third
comparison~\eqref{eq:comparison} takes us to canonical decryption in the mixed experiment.

\subsection{Equality at the center}\label{sec:center}

In the mixed experiment the slot carrying $\mu_0$ has index $\sigma\oplus e$. We can generate the two certified
slots and their encryption tapes in public order and sign the resulting body with its
actual masks. Neither the public key nor the path sampler nor canonical reads at unopened
receivers depend on a selector. At the first opening we can therefore draw a fair selector
and disclose consistently. At the first challenge instead, a fair ordering of the messages
suffices for this and all later challenges at the same receiver. No preceding query used
either deferred choice. Induction over commands gives equality of the accessible states,
including the weights of classical histories and aborts.

\subsection{Single-execution accounting}\label{sec:ledger}

The table follows one challenge side from real to mixed. Each sign refers to the raw gap
for a test that returns the final game bit. The direction of a coherent comparison also
fixes the signs of its interpolation coefficients.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcr@{}}
\toprule
Change & Sign or weight bound & Statistical cost \\
\midrule
Certify other prefix & 0 & $Ng_0\delta$ \\
Uniform tag, actual to canonical & $W_{\rm dec}$ & $2T\sqrt Z+X^{-6}$ \\
Install plan & 0 & $T_0'$ \\
Insert independent tag secret & $-1$ & 0 \\
Identify tag secrets & 0 & $2N\beta$ \\
Issued tag, canonical to actual & $W_{\rm dec}$ & $2T\sqrt Z+X^{-6}$ \\
Abort and enter~\eqref{eq:inactive} & $-1$ & $NQ\epsilon_R+N\alpha$ \\
Change inactive masks & 0 & $\epsilon_{\rm slot}+2Q\delta$ \\
Leave~\eqref{eq:inactive}, certify, remove abort & $+1$ & $NQ\epsilon_R+N\alpha$ \\
Mixed, actual to canonical & $W_{\rm dec}$ & $2T\sqrt Z+X^{-6}$ \\
\bottomrule
\end{tabular*}
\end{center}

Reverse the signs for the return trip on the other side, and reverse both for $\eta=-1$. In
particular every comparison has an absolute error bound before signs are chosen. All
conditional samplers were confined to statistical proofs. For all applications using up to two
extra outer comparisons in~\secref{multiple} we have
\[
\begin{aligned}
 S_0&\le3X^3,\quad \alpha,\beta\le2X\delta,\quad T_0'\le9X^{-123},\\
 \Gamma&\le6X^{-123}+12X^5\delta,\qquad Z\le18X^{-27}<X^{-26},\\
 E_{\rm stat}&\le 2(Ng_0\delta+T_0'+2N\beta+2N\alpha+2NQ\epsilon_R+
                   \epsilon_{\rm slot}+2Q\delta)+8(X^{-11}+X^{-6}) < X^{-4}.
\end{aligned}
\]
These follow by $4^{-B_c}\le X^{-256}$, $p-D=64D$, $H-h\ge65D$, $\epsilon_R\le X^{-63}$ and
the dimension bounds. The outer residual is at most $2Qh2^{h-H}<X^{-26}$. The raw total
absolute weight before statistical accounting is at most $6+6(1+1/1024)$ for the index game
and $6+8(1+1/1024)$ with the outer comparisons.

The statistical terms can be paid for by the gap of a separate test. On one unconditioned
input row the accounting test $D_*$ of~\cite{PW} accepts exactly when every row entry is zero
and the centered response lies in $[-T_e,T_e]$. A zero row occurs with probability $1/X$ and in the
genuine case its response always falls in this interval. Hence
\[
                   g(D_*)=X^{-1}(1-(2T_e+1)/q)\ge1/(2X).
\]
With coefficient $1/2$ for this test, the total absolute weight is at most $6403/512<13$ in the index game
and $1857/128<15$ with both outer changes. These bounds leave room for rounding at $K=13$ and $K=15$,
respectively. All signs, including the orientation, are fixed before the run. A negative
test complements the entire output, aborts included. For coefficient $c'$ we reserve
\[
                     \left\lfloor X^8 |c'|/K\right\rfloor
\]
points on a single fair grid of size $X^8$. Unassigned points give constant zero. The directed
coefficient error for any one test is at most $K X^{-8}$ since its absolute gap is at most
one. The number of tests including the accounting test is at most $7+8(1+D(D-1))<X$. Thus $K
g(\mathcal R_\eta)$ is at least the directed sum of raw gaps plus $\tfrac12 g(D_*)-15X^{-7}$.
This covers the entire statistical allowance since $X^{-4}+15X^{-7}<1/(4X)$. This
proves~\eqref{eq:gap} with zero final additive error even after rounding both the
interpolation weights and the mixture. The grid is sampled with exactly $8D$ fair bits. Run
just the selected test and ignore unused rows.

The number of decision rows for the index theorem is exactly the common allocation
\begin{equation}\label{eq:rows}
                  s_*=\max\{1,Nr(H+p),Qb,Nm\}.
\end{equation}
The accounting and unused branches may skip the adversary, or start a separate local simulated
game and ignore its output if exactly one invocation is desired.

\subsection{Exact example profiles}\label{sec:profiles}

The secret length $L_{\rm sk}=L_{\rm pk}+m+D+2M_0\Lambda$ includes the public copy. The
verifier independently adds the serialization fields. Here $\ell=n$.

\begin{center}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$n$ & $w$ & $D$ & $r$ & $b$ & $o$ \\
\midrule
2 & 125 & 250 & 86 & 16775461446 & 9795142016000 \\
64 & 143 & 9152 & 122 & 4296643403502 & 4979947952472064 \\
256 & 152 & 38912 & 156 & 61259825516356 & 70645621186363392 \\
1024 & 161 & 164864 & 198 & 734612913232210 & 860915091823919104 \\
\bottomrule
\end{tabular*}
\end{center}

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
$n$ & $L_{\rm pk}$ bits & $L_{\rm sk}$ bits & $L_{\rm ct}(n)$ bits \\
\midrule
2 & 4118000844573662250 & 4118024845168913251 & 39200420882864614291 \\
64 & 841897285671694738071586 & 841898197710723422718593 & 834597058324517933975729 \\
256 & 196336584572275595837053488 & 196336658224005476521206625 & 53505815960852502425929055 \\
1024 & 41222786139107090110461206086 & 41222792055029918113990921097 & 2926109706365134068092569745 \\
\bottomrule
\end{tabular*}
\end{center}

\section{State exposure, forward security and public updates}\label{sec:exposure}

A snapshot taken after an erasure may still include a copy of a key held elsewhere. We
therefore track records rather than counting handles. The same rule will cover a suffix of
time periods, a branch of a public tree and the first state after a private refresh.

\subsection{Opening sets}\label{sec:sets}

An honest retained record has a distinct index that follows every copy. Each handle has
public metadata and a publicly known, possibly empty set of indices. A snapshot returns
their full retained keys. The game checks the entire request before changing any set. If $\mathcal E$
contains all indices opened so far and $\mathcal J$ all challenge targets, a batch $S$ may open exactly
when $S\cap\mathcal J=\varnothing$, while a challenge at $a$ is legal exactly when $a\notin\mathcal E$. Success adds the new indices to
the corresponding union. Discarded generation tapes never enter a snapshot. An update may
restrict a set, add fresh independent indices or make copies. Pending and historical
holders obey the same rules.

Suppose public parsing assigns the same underlying index, context and ciphertext to a
challenge and the corresponding decryption, with identical replay rules. The simulator
allocates independent public entries in order, forwards the union for openings and handles
metadata locally. For a coherent call it computes the inner address reversibly, queries
into a blank target, XORs the required answer into the caller's target and clears the
scratch with a second query. Disabled branches have a fixed invalid address. Reversing the
address calculation leaves no branch flag. Thus even a superposition of handles for
different keys costs at most two queries. A classical commit follows the public transition
rule on the basis answer. Equality of each read unitary and induction on the intervening
classical outcomes give equality of accessible states, with no loss of advantage. A
public-only handle gives no private capability. Where archive reads are allowed, the
stored keys answer them.

\subsection{Fixed public key}\label{sec:fixed}

We use the linear construction of Canetti--Halevi--Katz
(CHK)~\cite[\S4.2]{CHK}: independent period key pairs, one public directory and
deletion of the expired secret prefix. The suffix method itself is not new.
Here the opening-set simulation keeps the coherent index bound intact even
when a disclosure contains many periods. It does not reduce the linear storage.

For a provisioned polynomial number $P_{\rm time}$ of periods, give each owner a list $D_i$ of
independent public entries $(i,t)$ in increasing order, $0\le t<P_{\rm time}$. This is the
unchanged public key. The state at $t$ keeps the directory and suffix of retained secrets from
$t$ on. Advancing to any $t'\in[t,P_{\rm time}]$ erases the removed prefix, including all
copies in live working memory. The final suffix is empty. An invalid command leaves the state
unchanged. Encrypt with entry $t$ under context $(\mathtt{FS},i,D_i,t,d_{\rm ad})$ and send
the $\operatorname{cl}(P_{\rm time})$-bit time and index ciphertext. Decryption checks the
time exactly. All lengths including zero time bits for one period are canonical.

The strengthened game allows archived reads and challenges at arbitrary times, overlapping
suffix disclosures, and single unchallenged openings. The monotone game is a restriction. The
suffix invariant is immediate by composition of restrictions. The log comparison includes the
owner, time, context and exact body across all copies, so~\secref{sets} proves FS-qCCA2 at
$K=13$ with perfect correctness. Storage at issue is $P_{\rm time} L_{\rm pk}$ public bits
plus $P_{\rm time}(L_{\rm sk}-L_{\rm pk})$ private bits, excluding metadata, using a shared
public copy. A snapshot at the following period can reveal all subsequent entries.

\subsection{Public tree UPKE}\label{sec:tree}

\paragraph{Update syntax.}
Jost--Maurer--Mularczyk (JMM)~\cite{JMM} introduced secretly key-updatable
public-key encryption for ratcheting. In the terminology of
Alwen--Fuchsbauer--Mularczyk (AFM)~\cite[pp.~6--9]{AFM}, JMM use asymmetric
\emph{long} syntax: separate algorithms apply public and private update material.
In \emph{short} syntax, encryption and decryption themselves advance the keys.
AFM identify implicit short, fork-capable UPKE in the hierarchical identity-based
key updates of Alwen--Coretti--Jost--Mularczyk (ACJM)~\cite{ACJM} for continuous
group key agreement (CGKA). Forking is a separate
property: copies of one parent can advance along different edges. Following
the distinctions surveyed by Manulis--Slamanig--Valbusa~\cite{MSV}, we specify
who supplies each update and what changes. The public tree permits sender-initiated
short updates and forks within a provisioned directory; it changes keys, not
stored ciphertexts. Private refresh is a separate operation.

\paragraph{Directory and updates.}
Fix a rooted ordered tree with $V$ vertices in topological order. A directory $D_0$ contains
its unique owner and generation name, topology and $V$ independent public entries. The public
key at $v$ is $(D_0,v)$ and a full state holds all secrets of the subtree including $v$.
Public advance checks the identical directory and a child edge, restricts to that subtree and
erases discarded material. Ordinary encryption at $v$ uses context
$(\mathtt{ordinary},D_0,v,d_{\rm ad})$. A short update encrypts under the \emph{parent} using
$(\mathtt{edge},D_0,v,w,d_{\rm ad})$, sends $(w,c)$, returns successor $(D_0,w)$ and empty
member and joiner tags. Here $w$ uses $\operatorname{cl}(V)$ bits. Select a child by a
declared public distribution or by caller choice. For example reduce a uniform
$\operatorname{cl}(\deg(v))$-bit integer modulo the degree, numbering from zero. Terminal
vertices allow ordinary encryption only.

The public checks require the same directory, empty tags, a valid edge and a successor
consistent with the ciphertext. A joiner with the authentic root checks directory membership
and eligibility for an outgoing edge. Invalid public data or exact replays produce no child.
At a full parent the index decoder runs. A successful commit creates a full restricted child. An
otherwise public-valid failed decryption creates a public-only child in the game. A
public-only parent gives no plaintext and only public-only children. A live receiver installs
on success only. Honest short challenges at full parents create a full child without
decrypting a logged challenge. Versions, duplicate handles and archived states share the same
log by directory, parent, context and exact ciphertext. A change to a child field is a
different context. Ordinary and edge domains are disjoint.

The game permits copies, forks on arbitrary valid edges, ordinary or short challenges at
eligible full or public-only vertices, and the openings of~\secref{sets}. The challenge child
can be exposed immediately. The subtree invariant, edge check and injective contexts prove the
hypotheses of~\secref{sets} and correctness by induction. This gives UPKE-qCCA2 at $K=13$,
data cost $L_{\rm ct}(\ell)+\operatorname{cl}(V)$ for a short update and linear initial
directory and private storage. Transmitting a directory costs its full length separately.

For a member challenge the forbidden set starts with the handle path to the target,
includes duplicates of its public-key and tag triples, and closes along submitted
decryption edges. Even a failed edge projects to a unique directory path. A full state
containing the target must lie at an ancestor and duplicate its path triple, proving the
bounded member implication. The score convention matters here. Let $V$ denote validity and $C$
a correct guess in the single-challenge game. A fair guess at a permanent conflict gives
signed score
\[
 \Pr[V\land C]-\Pr[V\land\neg C]
 =2\Pr[V\land C]-1+\Pr[\neg V]\ge 2\Pr[V\land C]-1.
\]
On a common run only $2\Pr[V\land C]-1$ is necessarily monotone under enlargement of $V$. The signed score
can decrease when a formerly invalid history carries an incorrect guess. The path argument
does not cover the detached case of~\secref{detached}.

\subsection{Recovery from new private input}\label{sec:generations}

\paragraph{Which compromise is covered?}
Dodis et al.\ study bounded key leakage~\cite{DHLW} and repeated leakage
bounded between successive key refreshes~\cite{DHLWrefresh}. Neither model
allows a complete snapshot of every retained receiver secret.
Here a new generation needs private material outside that snapshot. The
sender can deliver it confidentially, or the receiver can generate a new key
and publish its public part authentically. A public sender instruction alone
does neither. In particular, an independent receiver publication is essential
to the pad-list construction in \secref{publication}.

This is a per-recipient encryption guarantee, not a CGKA protocol.
Bartusek et al.~\cite{Bartusek} obtain logarithmic worst-case computation and
communication for CGKA with post-compromise security from \emph{decomposed} LWE.
Their random-oracle extension adds forward secrecy with sublinear communication
but linear refresh time. Our plain-LWE reduction uses no random oracle
but pays for independent entries; it makes no group-operation efficiency claim.

\paragraph{Generation and exposure.}
A receiver may issue a completely fresh directory after generating it privately. Alternatively
a sender can prepare a fresh public directory and deliver the matching retained secrets
confidentially from outside the exposed state. Count every pending copy from generation
through deletion, including any sender copy, as a holder. Erase generation coins before the
record becomes available. Require unique names, the correct predecessor, authentic issuance,
correct public copies and key syntax, atomic installation and no rollback. Older experiment
handles remain older states. The public transfer and, for the sender option, the private
transfer each cost $\widetilde O(Vn^3)$ bits. No authentication of a substituted root is
inferred from the encryption theorem.

All old states may be exposed, then a new generation challenged and the subsequently evolved
state exposed after deleting the challenged record. A standby copy in an earlier snapshot is
already covered. This follows by allocating disjoint blocks in~\secref{sets}, including all
pending holders. It gives PCS-qCCA2 with this private input at $K=13$ for multiple receivers
over arbitrary polynomially many generations. For $V=1$ the next fresh replacement suffices
for deletion.

There is a general correctness boundary. If the joint law of a snapshot and public
continuation $V_0$ with the eventual receiver state $S$ differs by at most $\delta_0$ in TV
from $(V_0,\mathcal D(V_0))$ for an efficient kernel, correctness errors
$\epsilon_0,\epsilon_1$ on distinct fixed messages imply a distinguishing gap of at least
$1-\epsilon_0-\epsilon_1-2\delta_0$ for that view. Indeed the probabilities that decoding
returns the second message differ by at least $1-\epsilon_0-\epsilon_1$ in the honest joint
law. Fresh encryption, decoding and this binary observation are common postprocessing for each
fixed message. In autonomous evolution with fresh local coins independent of the public
continuation given the complete snapshot, composing the receiver transitions gives
$\delta_0=0$. No delay by itself supplies the missing private input.

\section{Multiple sources and private refresh}\label{sec:multiple}

One fresh input suffices for recovery, but the sender may not know which input will remain
private. We first give the bound when a protecting component is designated. Removing that
designation has different costs depending on who publishes the next key.

\subsection{Outer encryption}\label{sec:outer}

We adapt the multiple-encryption compiler of Dodis--Katz
(DK)~\cite[\S4.1]{DK}. In its XOR-sharing case the components independently
encrypt shares, each bound to a fresh one-time verification key, and a signature
covers the ciphertext tuple. We also bind the version, position and update data.
The proof in \secref{designated} accounts for coherent decryption of the whole
tuple under adaptive exposure, not a separate decryption interface per share.

A version consists of $s\ge1$ ordered components. Honest records in different positions have
disjoint names. Each owner's authentic public key includes a fresh independent family of
the $r$ matrices from~\secref{slots} for the outer hash. These $rnHw$ bits persist across
versions. A component may occupy a directory vertex. Public and secret references to a
retained entry always preserve its name. The rules permit arbitrary public restrictions,
independent fresh replacements on an allowed subtree and single-record replacements
without a lifetime bound. Installation checks the public predecessor, fresh version and
contribution names, position, topology, exact public copy and the secret syntax
of~\secref{projection}. A failed installation changes nothing. Pending private updates and
copies at every holder count towards exposure.

A caller-supplied peer provides only bounded, syntactically admissible public and private
key data known from inception. The prescribed algorithms run locally on those data. At
fixed history a read is deterministic and computes a clean XOR, erasing all work. The peer
supplies neither a stateful callback nor a separate share oracle. Only honest
installations carry a correctness guarantee.

Version identity $\nu$ includes owner, generation, ordered names, public keys, directories and update
metadata. Handle numbers just reference versions. Let $d_*$ be the injective encoding of the
domain, $\nu$, outer matrices, mode, public edge choice and successor data if present,
external data and length $\ell$. For each encryption generate a new~\secref{slots} one-time
verification key $V^\circ$ under the outer matrices. Draw shares $x_1,\ldots,x_s$ uniformly
subject to $\bigoplus_i x_i=\mu$ by choosing all but one uniformly. Independently encrypt
$x_i$ at the indicated record with context $(d_*,V^\circ,i)$. Sign
$(d_*,V^\circ,c_1,\ldots,c_s)$. Send the unary length, any edge field, verification key,
component bodies and openings in that order. The length excluding edge data is exactly
\[
               \ell+1+2h^2+sL_{\rm ct}(\ell)+hH.
\]

\begin{samepage}
Only a version admits challenges and decryption. The game resolves the version and status,
checks canonical syntax, mode, edge, tags and successor against the public data and
excludes the complete logged tuple $(\nu,\mathrm{mode},d_{\rm ad},C)$ across copies. Only after those checks does it
reconstruct $d_*$ and verify the outer signature. The first applicable row determines the
answer and, for an edge commit, the child:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Condition & Answer & Child on edge commit \\
\midrule
Public check fails or outer log matches & Failure & None \\
Public-only parent or invalid signature & Failure & Public-only \\
Extra rejection in the simplified game only & Failure & Public-only \\
Any component fails or returns length $\ne\ell$ & Failure & Public-only \\
All components succeed at length $\ell$ & XOR of shares & Full, restricted \\
\bottomrule
\end{tabular}
\end{center}
\end{samepage}
Reads use~\secref{oracle} and never allocate. An eligible classical edge commit returns
the same answer and creates the indicated child. Ordinary requests create none. No
failure reveals a component position or a partial answer. The extra rejection of
\secref{designated} has the same failure effect on either side; it is absent in the real game.

On a short challenge the game logs and returns the fresh ciphertext without a decryption
request. Honest components pass by~\secref{crypt}. To determine child status, the game
locally decrypts each chosen peer's fresh component in context $(d_*,V^\circ,i)$ and checks for success at
length $\ell$. Only a full parent passing all checks gives a full restricted child; otherwise
the child is public-only. The checks expose no shares. A detached challenge never creates
a full handle (\secref{paths}).

\subsection{Protection by a designated component}\label{sec:designated}

\begin{lemma}[Designated protection]\label{lem:designated}
A challenge identifies one protecting position $i$, absent from the ciphertext. Require that
record honest and unopened, and protect it against subsequent opening at every holder. Test
whole snapshots before making any opening. Peers can be opened, supplied by the caller or
designated in other challenges. Different challenges may use different protecting positions.
\emph{The bound is $K=15$} with~\eqref{eq:rows} enlarged to at least $N_{\rm owner}rH$ rows.
Count all honest indices and at most $2s$ inner queries per outer read or commit, using the
maximum arity for padding.
\end{lemma}

\begin{proof}
The outer log excludes whole ciphertexts; the index log excludes designated triples. To
reconcile the two, on each side we simplify decryption at a full parent by refusing any
request containing a logged designated triple. This extra check follows the common checks
and outer verification and has the usual failure effects. It covers even a peer designated
earlier in another version.

In the simplified games the simulator samples the peer shares locally and submits $(\mu_0\oplus x,\mu_1\oplus x)$ at the
designated position, where $x$ is the XOR of the other shares. It signs locally. This gives
the exact uniform affine law on either side and logs only designated triples in the index
game. For a read the simulator queries permitted honest positions into scratch, computes
the XOR and statuses, copies only the answer and uncomputes. It handles chosen components
and changes of handles locally. Thus~\secref{sets} gives a single index-game adversary.

It remains to justify the extra refusal. We invoke~\secref{coherent} once on each real
side with all inner algorithms generated locally. At an address where decryption changes,
the earliest matching designated entry fixes through its context $d_*$, position, matrices and
outer verification key.
Since the outer log passed, the signed input or the openings differ. Equal digests on
different inputs give a base collision. Unchanged signed input gives a changed opening and a
collision. For different digests compare the first changed bit's opening to the corresponding
unopened string in that challenge. A different string gives a collision. The identical string
case is residual. Every collision gives all $r$ relations simultaneously, regardless of
repeated verification keys or alternative handles. In a simplified reference prefix, only the
digest of that unused string was needed, even in earlier coherent signature checks. At a
hypothetical address measurement select the request, entry and bit before comparison. The
guessing argument of~\secref{residual} bounds residual mass by $2Qh2^{h-H}$. The simulator for
this comparison samples all honest secrets and uses the decision matrix only for outer hashes.
Thus the comparison satisfies~\secref{coherent}. Before sampling in~\secref{ledger} we
combine all six inner and two outer comparisons with the six signed ordinary changes.
\end{proof}

\subsection{No designation at a single persistent first record}\label{sec:persistent}

In the two-component version the first record $a$ persists while each private refresh
replaces the second record $b_t$. A sender can generate the latter, publish its public key and
next counter, deliver its retained secret confidentially and erase the sender copy. The
receiver retains $a$ and replaces $b_t$ atomically after checking identifiers, predecessor,
public copy and secret syntax. A receiver
publication can also supply the second source. Copies of a second record stored by any party
are identified. A tree of second records and public restrictions is allowed. In the linear
replacement syntax the state and each private and public transfer are $\widetilde
O(n^3)+O(\log(t+2))$ bits. A complete corruption at any other epochs is compatible with
confidentiality at a freshly installed honest hidden second record.

Write $J_b$ for the second records of all challenges. A proposed challenge or exposure is
permitted only if the tentative result satisfies
\begin{equation}\label{eq:persistent}
            a\notin\mathcal E\quad\text{or}\quad \mathcal E\cap J_b=\varnothing.
\end{equation}
Include records known at allocation in $\mathcal E$. On refusal keep all sets unchanged. No
protecting position is declared. Let $F$ be the final indicator of $a\in\mathcal E$ and $Y$
the output. Decompose its expectation into the expectations of $Y{\bf1}_{F=0}$ and
$Y{\bf1}_{F=1}$. Enforce~\eqref{eq:persistent} locally \emph{before} deciding whether to stop.

\begin{itemize}
\item For the first summand designate $a$ throughout and stop with zero before the first
permitted exposure of $a$.
\item For the second designate each $b_t$ and stop with zero before a permitted operation
first makes $\mathcal E\cap J_b$ nonempty. The intersection could never again be empty,
so~\eqref{eq:persistent} would force $F=0$. On survival output $Y{\bf1}_{F=1}$.
\end{itemize}

Until stopping, every delegated call is legal and each complete read unitary agrees. A
stop depends only on an irreversible classical event and deletes only branches with zero
contribution. Each directed difference is covered by~\secref{designated}. A fair choice
between them gives $K=30$ with one invocation. For $u$ independent persistent receivers we
partition by all $u$ indicators: different receivers may rely on opposite sources in the
same history. Sampling a uniform indicator vector, enforcing the corresponding local stops
and checking the vector on survival gives the directed factor $15\cdot 2^u$. This is the cost of the
sender-only partition, not a lower bound.

\subsection{Multiple independent exposures with receiver publication}\label{sec:publication}

If the receiver can publish a version capsule and provision a finite list of fresh pads,
no partition by exposed receivers is necessary. This changes who issues the update and
hence the private update syntax.

For each receiver provision a persistent \emph{list} of independent uniform $b_{\rm
key}=L_{\rm sk}-L_{\rm pk}$ bit strings $a_t$, one per possible version, including branches.
The other input is a fresh private uniform string $b_t$ of that length, or a known string
chosen by the caller. Assign a unique unused slot before receiving this input, without
inspecting any hidden pads. The receiver generates an independent index key, publishes its
public part and
\[
             W_t=\mathrm{private}(sk_t)\oplus a_t\oplus b_t ,
\]
erases generation tapes and the temporary unmasked secret, and keeps the list and live second
inputs. Reconstruct the key in temporary scratch only. Bind the owner, version, capsule and
address in every index context. Authenticate the publication and count any holder of either
pad. Receiver snapshots include all pads on their list and all retained second inputs. A
caller-supplied second input is known already. Allow arbitrary snapshots and challenges under
the sole secrecy condition that \emph{no challenged slot has both pads known}. A whole-list
opening is one batch. The list can remain fixed even across exposures. When it is known,
recovery needs a new hidden $b_t$ and honest receiver issuance.

Allocate index keys in the game of~\secref{results}. For a slot with one known pad, the
capsule is uniform until the other pad is opened. For a slot with neither known, the capsule
and the first pad opened are independent uniform conditional on the index keys. Sample these
values lazily, using the supplied value when already known. When a second opening would
complete a pair, open the corresponding underlying index first and solve the equation for the
missing pad. Handle two simultaneous openings in a fixed order after checking the entire
union. Openings of unused pads fix their future values. If both inputs are known before
publication open that index immediately at publication. These rules are exact by the bijection
between an independent pad and the capsule for fixed key and other pad. The statement also
holds conditional on adaptive choices, since the hidden pad has no earlier use beyond this
equation and decryption depends only on the index key. Decrypt through the same index oracle
throughout. This proves~\eqref{eq:gap} with $K=13$ for any number of receivers, with no
designation, under this issuance model. It costs $b_{\rm key}$ persistent bits and one public
capsule per slot. The sender alone cannot issue this public capsule in the persistent
single-key syntax of~\secref{persistent}.

\section{Detached joiners with provisioned honest edges}\label{sec:detached}

\paragraph{Members and joiners.}
AFM~\cite{AFM} distinguish a member's existing handle from a joiner's key
verified relative to the root. For example, a joiner can present a path of
length two when only the root exists. Neither nonroot prefix need have a handle,
so the member argument in \secref{tree} cannot justify protection by an existing
ancestor path. We allow unrepresented paths and keep the submitted-decryption
closure, but use authentic directories, empty tags, actual full handles and the
budgets of Theorem~\ref{thm:main}. This is a bounded game, not an identification
with unrestricted AFM security.

\paragraph{Comparison with LuKEM.}
Alwen--Fuchsbauer--Mularczyk--Riepel (AFMR)~\cite[Theorem~1]{AFMR} prove
IND-M-CCA for LuKEM in the random oracle model (ROM), using key-homomorphic
encryption and a straight-line extractable zero-knowledge proof system. For
bounded depth and branching, their Shifty-IND-CPA term carries the factor
$q_{\rm enc}+q_{\rm dec}$, with separate proof-system advantages and additive
terms for oracle queries, spread and correctness. Our coherent comparison has
neither a query multiplier nor a final additive term. The price is the directory
size and explicit provisioning below. The encapsulation corollary in
\secref{normalization} is distinct from encryption of a chosen message.

\subsection{Game and construction}\label{sec:paths}

We use the following explicit AFM-style rules~\cite{AFM}. They isolate the detached-path issue
even when there is no pre-existing handle for any nonroot prefix. A root can be copied. A
handle consists of an owner, a path from that root, canonical empty tags, private capability
status and its creation history. The root has full status. Each nonroot handle has a unique
parent handle and is created by an honest short encryption (including an honest challenge
edge) or a submitted decryption as in~\secref{tree}. Advertised public keys are paths with the
authentic directory. There are no free full handles at arbitrary vertices. A duplicate
reference preserves the original creation times, status, origin and exposure identity. It
creates no fresh edge. A joiner can submit \emph{any} syntactically valid nonterminal path
with the authentic directory, including a path with no representatives. A detached challenge
encrypts at the supplied path and returns the ciphertext and public successor. It creates no
new full handle. A public-only successor can be represented by its advertised path without
allocating any secret state. A member challenge at a full handle gives a full successor.
Public-only successors can never generate full descendants.

Only full handles created by the experiment can be submitted as full parents. For a member
target forbid exposure of its path of handles, including duplicates of path triples. For a
detached target forbid exposure of all of that owner's handles already created before the
challenge. For both take closure along edges created by submitted decryptions, including
subsequent such edges. Stronger exclusions also suffice. A challenge edge is subsequent to the
designation of its parent target. Log exclusion is by public version across all handles. Pure
reads cannot create handles. Allow prior and later full-handle disclosures subject to these
forbidden sets. There is no arbitrary reveal of an individual directory entry in this game.
Enforce validity on the entire prefix, stopping with zero score for a permanent conflict or
using a fair guess for the single-challenge score of~\secref{tree}. For multiple challenges
take the union of their exclusions. We bound directed differences of the output bit with
invalid histories scored zero. The single-challenge success score follows by awarding a fair
guess on invalid histories, with the minor convention explained below.

The public budgets $F_0,Q_0$ are positive and count honest edge draws and challenges across all
owners. The maximum depth is $d_0\ge1$. Polynomial time requires polynomial directory counts
below. Submitted edges, successful or not, have no separate cap beyond the game clock.
Every honest encryption, including a challenge, samples a fresh uniform label and counts
towards $F_0$. A public encryption by the adversary confers no full handle; submitting it
creates a decryption edge.

For these budgets the construction requires the following number of coordinates and field
size:
\[
 R_c=\operatorname{up}(32F_0Q_0\cdot16D),\quad
 f=\operatorname{up}(\operatorname{cl}(R_c)),\quad k_c=2^f .
\]
Over the field from~\secref{code} of size $k_c$, we encode each $16D$-bit label by evaluations at
the first $R_c$ points. The $16D$ bits are the polynomial coefficients in order from the constant
term. Two distinct labels agree in fewer than $16D$ coordinates: repeated division bounds the
number of roots of a nonzero degree-$a$ difference by $a$. Each honest edge gets an
independent uniform $16D$-bit label, even when its parent recurs.

An owner provisions $R_c$ independent complete directories of arity $k_c$ and depth $d_0$. In
directory $i$ a path follows coordinate $i$ of every successive label. The full state is the
union of the projected subtrees; advancing restricts each one. The public checks compare
the full labels, successor paths, directory, tags and depth. The encryption
of~\secref{outer} uses all $R_c$ current projected records but binds the \emph{unprojected}
path and new label in the context. Agreement at some coordinates therefore cannot make
distinct paths or successors share a log entry. Root verification needs only the authentic
directory and canonical path. Updates may reach but never leave the terminal level. The
short data length and per-owner index count are
\[
 16D+\ell+1+2h^2+R_c L_{\rm ct}(\ell)+hH,\qquad
 N_{\rm dir}=R_c\sum_{a=0}^{d_0} k_c^a .
\]
Add the public directory if transmitted. There are $N_{\rm dir}$ entries on each side at
issue, plus one public family of outer matrices and metadata. All honest installations are
perfectly correct. There is no shared setup or path proof. The directory costs are substantial
even for fixed depth. The branch labels themselves range over $X^{16}$ possibilities.

\subsection{A counting lemma for realized histories}\label{sec:counting}

\paragraph{Checking the index cap.}
Even one owner with $F_0=Q_0=1$ at $n=256$ has $D=38\,912$, $R_c=2^{25}$ and
$k_c=2^{32}$. Depth two needs $2^{25}(1+2^{32}+2^{64})>2^{89}$ entries,
exceeding $2^J=2^{64}$. Thus the single-index examples of \secref{profiles}
do not by themselves certify a detached deployment.

\paragraph{Safe coordinates.}
For a complete valid history let $G_{\rm safe}$ be the coordinates $i$ such that \emph{no}
disclosed state contains the projected record at coordinate $i$ of \emph{any} challenge. This
is computable from public paths and the classical calls. Fix a detached target once submitted.
Mark an accident if a subsequent honest edge from a proper prefix of that target takes the
exact next label. Its conditional probability per honest edge is at most $X^{-16}$, whatever
the preceding quantum computation. Sum over at most $Q_0F_0$ pairs. Here and below the
effective budgets can be taken $\le2^J$.

Outside these accidents,
\begin{equation*}\tag{7a}\label{eq:coverage}
              |G_{\rm safe}|/R_c\ \ge\ 1-16DF_0Q_0/R_c\ \ge31/32.
\end{equation*}
To prove this, fix a target and an allowed full snapshot of the same owner. Along the creation
ancestry of the snapshot start at the forbidden root and take the first edge leaving the
forbidden set. Closure forces an honest edge. For a member, its endpoint cannot be any prefix
of the target, by the duplicate rule. For a detached challenge, the edge is subsequent to the
challenge as its endpoint is outside the initial base. If that endpoint were a prefix, the
edge would be an accident. This reasoning uses handle ancestry even when another handle has
identical public data. If the endpoint extends strictly beyond the target, no descendant
subtree covers the target in any coordinate. Otherwise there is a first differing label at or
before target depth. Coverage by any descendant requires agreement at that coordinate of these
two different label encodings. The same fewer than $16D$ coordinates suffice to cover all such
descendant exposures. Summing once per possible departing honest edge and target
proves~\eqref{eq:coverage}. Repeated disclosures and maliciously chosen continuations do not
increase that count. The argument allows empty and previously absent detached prefixes.

\subsection{One designation and exact normalization}\label{sec:normalization}

The simulator draws one uniform coordinate $i$ before the run and designates it
throughout~\secref{designated}. After enforcing the declared validity rules it stops with
zero \emph{before} forwarding a challenge or opening that would conflict there. At fixed $i$
the surviving complete valid transcripts have exactly the real subdistribution restricted
to $i\in G_{\rm safe}$. To see why, each permitted challenge has the same affine share law for every $i$,
every actual read agrees as a unitary, and the extra stop removes just those histories
with a permanent conflict at this coordinate. The simulator need not predict the exposure
pattern.

On survival with original score bit $Y$ and $p=|G_{\rm safe}|/R_c>0$, return $Y$ with probability
\[
 X^{-8}\left\lfloor X^8\min\{1,(31/32)/p\}\right\rfloor
\]
and zero otherwise. Mask invalid histories to zero. For each side the expectation differs from
$(31/32)\mathbb E[Y{\bf1}_{\rm valid}]$ by at most $X^{-8}+Q_0F_0X^{-16}$,
by~\eqref{eq:coverage} and the subdistribution identity. Public paths and disclosure lists
suffice for computing $p$ without observing queries. For the single-challenge guessing score
apply this construction to \emph{both} guess outcomes through a centered output convention. On
a stop or invalid history return a fair bit. On survival use the indicated probability for
returning the original guess, otherwise a fair bit. The expected centered output $Y-1/2$ then
has exactly the same multiplicative normalization and at most the same error. Orient the guess
so that the directed difference is the signed correctness score. Fair guessing on invalid
histories contributes zero and this score dominates
$2\Pr[\mathrm{correct}\land\mathrm{valid}]-1$.

For this single adversary the signed comparison of Lemma~\ref{lem:designated} now needs
rescaling by $32/31$ before accounting. The rescaled absolute weight and the additional half for
accounting sum to at most
\[
      (32/31)(6+8(1+1/1024))+\tfrac12 = 1855/124 < 15.
\]
The statistical allowance is at most
$(32/31)(X^{-4}+2X^{-8}+2Q_0F_0 X^{-16})+15X^{-7}<1/(4X)$ including final grid rounding.
On the grid of $X^8$ points from~\secref{ledger} we round the absolute values of the scaled
rational coefficients down. This gives~\eqref{eq:gap} with $K=15$ in this game and the
allocation~\eqref{eq:rows} enlarged for outer matrices. The corresponding KEM encrypts a
uniform $n$-bit key. Returning uniform $k$ and challenging on $(k,k')$ with $k'$ independently uniform
produces exactly the real and independent-key laws.

The budget $F_0$ is a construction parameter. For a fixed polynomial $F_0$, a larger
polynomial number of honest forks lies outside this result. Even if all such handles fit the
adversary's clock,~\eqref{eq:coverage} need not hold. This is a bounded detached theorem, with
a stronger path choice than the directory-only member argument. The unrestricted AFM question
remains open here.

\section{How much private state must survive?}\label{sec:storage}

Erasure constrains not only which keys a snapshot may contain but also what information
the remaining state must carry. In the mixed experiment, a local state lets its holder
read an orientation that other branches cannot predict. The question is when these local
requirements add, even if an update can recode the state or draw fresh coins.

\paragraph{Comparison with puncturable encryption.}
Barooti et al.~\cite[Appendix~G.1, p.~56, Theorem~11]{Barooti} give an
information-theoretic state-size argument for perfectly correct puncturable
encryption. In their notation, with $n$-bit tags, at most $n_p$ punctures,
$k$-bit states and $(n_p,T_{\lambda,n_p},2^{-\gamma})$-OW-PUN-CPA security
for the time in their Figure~24, they obtain, for $n_p<2^\gamma$,
\[
 k\ge \log_2\binom{2^n}{n_p}-\frac{2}{1-n_p/2^\gamma}.
\]
Here $n$ is a tag length, not the lattice dimension. Their count distinguishes
arbitrary puncture sets under a one-way security hypothesis. Our bound counts
locally decodable orientations in a common statistical experiment on a fixed
tree. It requires neither arbitrary puncturing nor immutable records, and does
not follow from correctness and computational security alone.

\subsection{Model}\label{sec:model}

Constant loss alone imposes no storage format. Our first bound concerns forward proofs
with a common statistical experiment, including the proof above. The separate rank bound
for publicly linear updates will not require that experiment.

Fix the intermediate experiment of a forward proof. The public data are $P_{\rm pub}$, the
private source at setup is $Z_0$, and the initial state is generated from them. Include in
$Z_0$ any persistent hidden tapes used to generate mixed challenges. Starting at any vertex
$x$, all states below $x$ can be generated jointly from its state $S_x$, the public data and
new independent evolution coins, by making copies and following the prescribed edges. In
particular the vector of descendant states including $S_x$ is conditionally independent of
$Z_0$ given $(P_{\rm pub},S_x)$. The algorithms can derive new records, change dimensions, use
randomized nonlinear encodings, and erase or rerandomize arbitrary parts. No fixed incidence
or linearity is assumed. Public paths are fixed in this statement. Public side data dependent
on the source must be included in $P_{\rm pub}$.

\begin{samepage}
We exclude zero-bit tests, so $b_v\ge1$ for every tested vertex.
For each vertex $v$ assume the proof can make a mixed challenge $C_v$ carrying a uniform
independent $b_v$-bit orientation $B_v$, from $(Z_0,P_{\rm pub},B_v)$ with coins independent
of the evolution tapes. Each such challenge is a separate test of the \emph{same} source law.
Suppose the following hold for a descendants-first ordering of the subtree.

\begin{enumerate}
\item From $(P_{\rm pub},S_v,C_v)$ a decoder, possibly just the retained part of the mixed
decoder, recovers $B_v$ with error at most $e_v\le1/2$.
\item With $S_{<v}$ the earlier states in that order, $(B_v,P_{\rm pub},S_{<v},C_v)$ is within
TV $\delta_v\le1/2$ of the product of uniform $B_v$ and its actual remaining marginal.
\end{enumerate}
\end{samepage}

Every earlier vertex is outside the path to $v$. Thus privacy against simultaneous off-path
states suffices, as does privacy just against the indicated prefix. For one bit a distance
$\alpha$ between the two side marginals gives $\delta_v=\alpha/2$. The hypotheses concern one
statistical endpoint of a proof that may also use computational changes. No requirement is put
on the actual ciphertext being statistically private. The key length bound at that endpoint
must transfer to the implementation, for example by using the same key format and maximum
lengths.

\subsection{Sharp bound}\label{sec:bound}

\begin{theorem}[Conditional private storage]\label{thm:storage}
Let $h_2(t)=-t\log t-(1-t)\log(1-t)$ with zero terms interpreted continuously. Use base-two
entropy $H(A)=-\sum_a p(a)\log p(a)$, conditional entropy averaged over the conditioning
variable, and $I(A;B\mid C)=H(A\mid C)-H(A\mid B,C)$. Under the hypotheses of
\secref{model}, the private capacity at $x$, in bits, satisfies
\begin{equation}\label{eq:storage}
\begin{aligned}
 \log|\mathcal S_x| &\ge H(S_x\mid P_{\rm pub}) \\
 &\ge \sum_{v\succeq x}
  \max\{0,\ b_v(1-\delta_v)-h_2(\delta_v)
             -h_2(e_v)-e_v\log(2^{b_v}-1)\}.
\end{aligned}
\end{equation}
For $b_v=1$ and $e_v=\delta_v=0$ at every vertex, this gives
$H(S_x\mid P_{\rm pub})\ge |\operatorname{subtree}(x)|$, or \emph{one bit per vertex}. A chain of
$P_{\rm time}$ periods needs at least $P_{\rm time}$ initial private bits and a tree at least
$V$. In particular pure compression to $\mathrm{poly}(n)\log P_{\rm time}$ with a fixed
polynomial independent of unrestricted polynomial provision sizes cannot satisfy this model
for all such sizes.
\end{theorem}

\begin{proof}
Fresh coins can increase the entropy of each descendant without telling it anything about
the original source. We therefore count the information about that source revealed by
adding one state at a time, in descendants-first order.

Factoring joint probabilities and adding logarithms gives the entropy chain rule.
Concavity of $-t\log t$ shows that conditioning cannot raise average entropy. Averaging over
permutations gives the maximum $\log m$ on $m$ points. Subtraction gives nonnegative conditional
mutual information and its chain rule. If $A$ and $C$ are independent conditional on $B$ and
common data $W$, then $I(A;C\mid W)\le I(A;B\mid W)$ by expanding $I(A;B,C\mid W)$ in the two possible orders.

Fix $v$ and put $U=(P_{\rm pub},S_{<v})$. Conditional on $(U,C_v)$ couple $B_v$ to a uniform
variable with mismatch probability averaging at most $\delta_v$. Such a coupling matches the
common masses first and assigns the residuals separately. Entropy of the uniform variable
given $U,C_v$ is $b_v$. Encoding it by $B_v$, the mismatch bit and at most $b_v$ more bits in
case of mismatch shows
\[
 H(B_v\mid U,C_v)\ge b_v-h_2(\delta_v)-\delta_v b_v .
\]
Given the decoder output, it takes the error indicator and at most $\log(2^{b_v}-1)$ bits of
remaining entropy on error to specify $B_v$. Independent decoder coins can be included without
changing the conditional entropy of $B_v$. This gives
\[
 H(B_v\mid U,C_v,S_v)\le h_2(e_v)+e_v\log(2^{b_v}-1).
\]
Concavity accounts for averaging the error indicators. To relate the two entropy estimates
to the source, observe that
\[
 I(S_v;Z_0\mid U)
 \ge I(S_v;B_v,C_v\mid U)
 \ge I(S_v;B_v\mid U,C_v).
\]
The first inequality uses the conditional independence of the mixed test from evolution given
the source and public data. The second discards a nonnegative term. Summing the left side
gives $I((S_v)_{v\succeq x};Z_0\mid P_{\rm pub})$ by the chain rule. This is at most
$I(S_x;Z_0\mid P_{\rm pub})\le H(S_x\mid P_{\rm pub})$ by the evolution hypothesis. This
proves~\eqref{eq:storage}, even when the marginal entropies of the derived states are inflated
by new private coins.
\end{proof}

\paragraph{A sharper estimate for imperfect tests.} For $m'=2^{b_v}$ replace the privacy term
$b_v(1-\delta_v)-h_2(\delta_v)$ in~\eqref{eq:storage} by $b_v(1-\delta_v/(1-1/m'))$ if
desired. Indeed $-t\log t$ lies above the chords between $0,1/m',1$ by concavity. Sum these
two linear pieces on the posterior probabilities. The deficit from $b_v$ is at most
$b_v/(1-1/m')$ times the sum of excesses over $1/m'$, which is precisely the posterior TV
times that factor. Average over $(U,C_v)$. This privacy bound is exact for a mixture of
uniform and fully determined posteriors.

For $b_v=1$ the following joint replacement for the \emph{whole summand} is stronger. Put
$\alpha_v=1-2\delta_v$ and
\begin{equation}\label{eq:binary}
 \Phi(\alpha_v,e_v)=
 \begin{cases}
  \alpha_v[1-h_2(e_v/\alpha_v)] & \text{if }0\le e_v<\alpha_v/2,\\
  0 & \text{otherwise}.
 \end{cases}
\end{equation}
For each fixed $U,C_v$ let $p'$ be the smaller posterior mass before seeing $S_v$ and let $d'$
be the conditional mean of the smaller posterior mass after seeing it. Ignoring information is
possible, so $0\le d'\le p'\le1/2$. The optimal error is at most the given decoder's error on
average. By entropy concavity the information at these data is at least $h_2(p')-h_2(d')$.
This is at least $2p'[1-h_2(d'/(2p'))]$ for $p'>0$. The difference of the two expressions is
zero at $d'=p'$ and its derivative in $d'$ is $-h_2'(d')+h_2'(d'/(2p'))\le0$. Continuity covers zero. We average with weights
proportional to $2p'$ and invoke convexity of $1-h_2$. Since
$\mathbb E[2p']\ge\alpha_v$, $\mathbb E[d']\le e_v$ and $1-h_2$ is nonnegative and decreasing
on $[0,1/2]$, the result is at least~\eqref{eq:binary}. The all-zero-weight case also
gives~\eqref{eq:binary}.

The local information estimate~\eqref{eq:binary} is attainable. In the common setup,
include a flag in $P_{\rm pub}$ and an independent fair bit in $Z_0$ before generating
the state. With probability $1-\alpha_v$ the flag selects a constant state and direct
publication of the orientation. Otherwise publish the orientation XOR the source bit
and give the state that bit through an
independent binary symmetric channel of crossover $\min(1/2,e_v/\alpha_v)$. Omit this branch
at $\alpha_v=0$. The prior TV is exactly $\delta_v$, and the conditional mutual information
between the source and state is~\eqref{eq:binary}. This example concerns a single increment.
For exact privacy and zero error one can attain the bound simultaneously at every subtree.

Give each vertex an independent fair bit, retain the subtree vector through any invertible
recoding, restrict by decoding and recoding in a new basis, and output $C_v=B_v\oplus Z_{0,v}$
in the statistical test. For larger $b_v$ take independent strings. This witnesses sharpness
of the inequality, without asserting a one-bit implementation of LWE encryption.

For~\secref{center}, use the two-certified-slot source, the actual stored selector, and the
fixed pair $(0,1)$. Make a single issued mixed challenge with the orientation bit as the side.
For this test allow an explicit failure symbol on issuance failure. The failure probability is
at most $T_0'$. The retained direct decoder recovers the side on every success,
by~\secref{crypt}. Guess fairly on failure. The mixed law with any collection of off-path
snapshots is identical for the two orientations by flipping the single target selector.
Independent generation and erasure give the required conditional independences.
Thus~\eqref{eq:storage} applies with $\delta_v=0$, $e_v\le T_0'/2$, with a vanishingly small
deficit. One may also use the direct part of a mixed payload with the ordinary uniform tag and
remove the issuance failure entirely for this \emph{storage test}. The direct answer ignores
the joint equality test. The bit bound remains distinct from a lower bound of
$\widetilde\Omega(n^3)$ bits per delegated state.

For the independent-record implementation alone there is a stronger entropy count for exact
recovery of the retained keys. Each of the $M_0\Lambda$ ternary mask entries has entropy
$3/2$. Their only public dependence is through at most $v w\Lambda$ projection bits. Even
conditional on all other independent generation data, each record retains at least
$(3M_0/2-vw)\Lambda$ bits of conditional mask entropy. For exact reconstruction of all
descendant records from $S_x$ this lower bound adds over their independent keys, by the same
data processing argument. Its order is $\widetilde\Omega(n^3)$ per record. Deriving a
different decryption state need not reconstruct any of these masks.

\subsection{Additional private inputs and detached siblings}\label{sec:extra}

Suppose the joint evolution of a subtree uses additional private information $L_x$ about
$Z_0$. Conditional independence given $(P_{\rm pub},S_x,L_x)$ gives the same lower bound as
in~\eqref{eq:storage} on the combined capacity
\[
 H(S_x\mid P_{\rm pub})+H(L_x\mid S_x,P_{\rm pub}).
\]
Indeed the extra term in the source information is $I(L_x;Z_0\mid S_x,P_{\rm pub})$, which is
at most the second entropy. Independent evolution coins $R_{\rm ev}$ may have positive
entropy, but supply no additional \emph{conditional source information}:
\[
 I(R_{\rm ev};Z_0\mid S_x,P_{\rm pub},L_x)=0.
\]
They need not be counted as a separate private input.

Here is a different consequence that only needs a sequence of legal sibling exposures. Suppose
a target can be sampled as a detached honest child by public coins, followed by $a$
independently sampled honest sibling handles from the root which may all be exposed. Condition
on the public data. Write $(L_i,S_i)$ for the public child description and full private state
of the $i$th independent draw. We consider $m_1$ such draws, with public descriptions
independent of $Z_0$ given the public root and all states generable from $S_{\rm root}$ and fresh
independent coins. Assume a mixed test for the $i$th target depends only on $Z_0$, public
data, $L_i$, orientation and fresh test coins. Assume the decoding and statistical conditions
of~\secref{model} given the previous $i-1$ public descriptions and states, for each $i\le
m_1$. These conditions follow from sibling privacy for $a=m_1-1$ and fewer draws when the
public transcript law is exchangeable and these disclosures are legal. Any exception to
legality must be charged in the parameters, for example by adding its probability to a bound
from a coupling to a private distribution, with a factor two if replacing both the joint and
its marginal.

The argument for~\eqref{eq:storage} now conditions on $U=(P_{\rm pub},(L_j,S_j)_{j<i},L_i)$. Each summand
is at most $I(S_i;Z_0\mid U)$, itself at most the chain-rule increment for the pair
$(L_i,S_i)$. Thus $m_1$ exact binary tests require \emph{at least $m_1$ private root bits}.
Equality of the public path space with a provisioned directory is unnecessary. Small uniform
errors give $(1-o(1))m_1$ bits. A fixed polynomial root state therefore cannot meet these
hypotheses for every polynomial number of honest detached siblings. This explains a limitation
of this form of mixed proof. It does not apply to proofs that, for example, program a
different joint setup for different targets or use computational privacy at the center.

\subsection{A separate bound for publicly linear state evolution}\label{sec:rank}

Let the public path fix linear descriptions over a finite field of size $q_0$. In an affine
representation of the root secret $z$, each node holds $A_v z+d_v$ with public matrices and
offsets. Require the transition identities to hold as formal affine maps on the full ambient
space. Public affine transitions then imply $\mathcal R_w\subseteq\mathcal R_v$ along each
edge, where $\mathcal R_v$ is the row space of $A_v$. Arbitrary compression by a publicly
invertible recoding is allowed. Suppose security requires that a permitted joint view of the
off-path frontier cannot determine the target's decoder state by public linear postprocessing.
This condition follows from confidentiality and perfect correctness for any efficiently
presentable violating schedule on a nonnegligible mass of keys, by the correctness boundary
in~\secref{generations}. The following rank assertion is pointwise for descriptions with the
stated non-determination property. For random descriptions the structural conclusion holds
outside the probability of violating that property.

For every protected $v$ one then has
\[
         \mathcal R_v\not\subseteq\sum_{u\not\preceq v}\mathcal R_u.
\]
Indeed the sum is already attained by the children of $v$ and off-path children of proper
ancestors, by containment. Inclusion would express every required affine coordinate as a known
affine combination. More generally write $d'_v$ for the dimension of $\mathcal R_v$ modulo its
intersection with this sum. In a descendants-first order each earlier row space belongs to the
excluded sum, so adjoining $\mathcal R_v$ raises the running rank by at least $d'_v$. All are
contained in $\mathcal R_x$ for descendants of $x$. Consequently
\[
                \operatorname{rank}A_x\ge\sum_{v\succeq x}d'_v .
\]
One independent coordinate per vertex attains equality for $d'_v=1$, even after arbitrary
public changes of basis. This is a dimension bound for affine states, independent of the
statistical endpoint. It gives bit entropy of that many field symbols if the root coordinates
are uniform conditional on the public data. A general nonlinear computational delegation need
not satisfy the row-space premise.

\section{Reproducibility and limitations}\label{sec:checks}

The constructions are asymptotic. At $n=256$ one public entry alone exceeds
$10^{26}$ bits. A selected interpolation branch can use up to $4096D^4$ local
uniform arrays. These are simulation costs, not additional decision inputs.
The direct $15\cdot 2^u$ sender-only argument is not a loss lower bound. Constant
loss in that syntax for unboundedly many persistent receivers, unrestricted
detached security and compact nonlinear computational delegation remain open
here. Theorem~\ref{thm:storage} bounds private capacity, not public directory size.

The command \texttt{python3 -I -B -W error verify.py} runs the finite checks in the
release directory. The program is deterministic, writes no files and requires only Python's
standard library. Its checks cover 543 parameter profiles, 5,430 serialization lengths,
small field and decoding identities, compiled verification and path laws, moment and
displacement estimates, clean XOR circuits, 4,096 interference terms, interpolation and
signed coefficient budgets. It also checks exposure histories, detached paths and storage
examples. The triangular-noise square-root comparison is numerical; the security margins
and signed weights use integer or rational arithmetic. These examples establish neither
the general proof nor the decision assumption.

At the epoch boundary, the receiver can discard the expired key. What it must retain
depends on how it will reach the next epochs. In the exact binary mixed experiment,
public evolution with fresh independent coins still requires one private bit for every
vertex left in the subtree. A new private generation restores secrecy after exposure by
supplying a source outside the copied state.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}